\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\usepackage{graphicx}
\colorlet{linkblue}{Blue}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Pp}{\mathbb P}
\newcommand{\cP}{\mathcal P}\newcommand{\law}{\mathcal L}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\tr}{tr}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\PSD}{\mathbb S^d_+}
\newcommand{\cA}{\mathcal A}
\newcommand{\cJ}{\mathcal J}

\newcommand{\lm}{\lambda_{\max}}

\DeclareMathOperator{\divv}{div}

\DeclareMathOperator{\dist}{dist}

\newcommand{\one}{\mathbf 1}
\newcommand{\Frob}[1]{\lVert#1\rVert_{\mathrm F}}
\newcommand{\ad}{a_{\dagger}}
\newcommand{\Ast}{A_*}
\DeclareMathOperator{\ran}{Ran}
\newcommand{\Vfull}{\mathcal V}
\newcommand{\Bend}{\mathcal B}

\newcommand{\ac}{\mathrm{ac}}

\newcommand{\Vito}{V_{\mathrm{It\hat o}}}
\hypersetup{pdftitle={Full-marginal martingale Benamou--Brenier transport: attainment and necessary jumps}}
\title[Full-marginal martingale transport]{Full-marginal martingale Benamou--Brenier transport:\\attainment and necessary jumps}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
Every \(W_2\)-continuous square-integrable peacock has an optimal
c\`adl\`ag martingale for the full-marginal Bass action. Its value is an
attained optimization over positive matrix covariance measures and an
exact inverse-Hessian dual. All optimizers have one common absolutely
continuous covariance density. Their remaining covariance is a fixed
positive semidefinite defect, which vanishes exactly when the optimum
has an It\^o realization. In dimension one, It\^o feasibility forces
the entire relaxed covariance to be diffuse and unique, and every
unrestricted optimizer is It\^o.

In every dimension at least two, we construct a compact affine marginal
curve which has exact It\^o realizations but whose optimizers must jump.
Its positive diffuse occupation density coexists with atoms. The unique
relaxed covariance contains an explicit rank-one segment flux, and an
optimizer with at most one jump realizes that flux. Every continuous
competitor has smaller action, even with singular continuous brackets.
Every It\^o maximizing sequence has the same exact covariance
concentration, and every fixed superlinear covariance budget has a
quantitatively positive gap.

Every vanishing-mesh maturity grid recovers the full-marginal value and
has optimal stochastic cluster points. For the constructed curve, all
grid covariance and Brownian cross-covariance measures have explicit
limits, while continuous path laws have no weakly convergent
subsequence. Gaussian regularization gives analytic, everywhere positive
marginal densities with smooth bounded uniformly elliptic diffusion
realizations and the same limiting failure of continuous-path compactness.

One optimizer works for every nonnegative deterministic time weight, and
the value tensorizes. For absolutely continuous covariance curves,
equality in the sharp covariance bound characterizes Gaussian
convolutions of any initial law. An exact pseudoinverse deficit controls
whole paths under only integrability of the covariance derivative.
\end{abstract}
\maketitle

\section{Introduction}

The two-endpoint martingale Benamou--Brenier problem selects a continuous
martingale closest to Brownian motion. Prescribing its law at every time
can force every optimal martingale to jump, even when continuous
It\^o models realize the entire curve. We prove the general attained
relaxation and construct this obstruction in every dimension at least
two. The same covariance theory determines the limits of optimal
calibrations on arbitrary refining maturity grids.

Throughout the general theory, \(T>0\) and
\(\mu=(\mu_t)_{0\le t\le T}\) is a \(W_2\)-continuous curve in
\(\cP_2(\R^d)\) satisfying \(\mu_s\cx\mu_t\) for \(s\le t\).
Such a curve is called a peacock. Put
\[
 m(dt,dx)=dt\,\mu_t(dx),\qquad
 e(t)=\int|x|^2\,\mu_t(dx),\qquad E=e(T)-e(0).
\]
For a square-integrable c\`adl\`ag martingale \(M\), let
\(\alpha_tdt\) be the part, absolutely continuous in physical time,
of the bracket of its continuous martingale part. Define
\begin{equation}\label{gen-eq:value}
 \cJ(M)=\E\int_0^T\tr\sqrt{\alpha_t}\,dt,\qquad
 \Vfull(\mu)=\sup_{M_t\sim\mu_t\ \forall t}\cJ(M).
\end{equation}
Quadratic variation is initialized at zero. Jumps and singular
continuous brackets contribute to the prescribed marginal evolution
and total quadratic variation, while their direct reward is zero.
We use the separate notation
\begin{equation}\label{eq:intro-action}
 \Vito(\mu)=\sup_{\substack{M_t\sim\mu_t\ \forall t\\
                         M\ \mathrm{It\hat o}}}\cJ(M)
\end{equation}
when the competitors are continuous martingales with absolutely
continuous bracket. The curve is \emph{It\^o-feasible} when this class
is nonempty.

Let \(\Bend(\lambda,\nu)\) be the unit-time endpoint value of
Backhoff-Veraguas, Beiglb\"ock, Huesmann and K\"allblad~\cite{BBHK}.
For a partition \(\Pi=\{0=t_0<\cdots<t_n=T\}\), put
\begin{equation}\label{gen-eq:partition}
 V_\Pi(\mu)=\sum_{i=0}^{n-1}\sqrt{t_{i+1}-t_i}\,
                  \Bend(\mu_{t_i},\mu_{t_{i+1}}).
\end{equation}
\begin{maintheorem}[Stochastic attainment and all finite-maturity limits]\label{gen-main:attainment}
The value \(\Vfull(\mu)\) is attained, and
\begin{equation}\label{gen-eq:allpartitions}
 \Vfull(\mu)=\inf_\Pi V_\Pi(\mu)
            =\lim_{n\to\infty}V_{\Pi_n}(\mu)
 \quad\text{whenever }|\Pi_n|\longrightarrow0.
\end{equation}
For each \(n\), concatenate the optimal endpoint Bass bridges on \(\Pi_n\), and couple them with their driving Brownian motion. Every subsequence has a further subsequence converging in law, for convergence in measure on time with endpoints retained, to an optimal full-marginal martingale and a Brownian motion in their common filtration. Their marginal laws converge uniformly in \(W_2\).

The closest co-adapted Brownian cost is also attained and equals
\begin{equation}\label{gen-eq:brownian-cost}
 \min_{M,W}\E\tr[M-W]_T=E+dT-2\Vfull(\mu).
\end{equation}
Here \(W\) is standard Brownian motion in the common filtration and \(M\) has the full prescribed marginal curve.
\end{maintheorem}

For a finite positive semidefinite matrix measure \(A\) on \([0,T]\times\R^d\), write \(A=a\,m+A^\perp\) for its Lebesgue decomposition relative to \(m\), and set
\[
 \mathcal F(m,A)=\int\tr\sqrt a\,dm.
\]
The relaxed covariance constraint is \(\partial_t\mu=\tfrac12\divv\divv A\), including the prescribed endpoints in the weak formulation. Let \(\mathfrak A(\mu)\) be its finite positive matrix-measure solutions.

\begin{maintheorem}[Exact relaxation and the common covariance]\label{gen-main:relaxation}
The set \(\mathfrak A(\mu)\) is nonempty and weakly compact, and
\begin{equation}\label{gen-eq:relax-intro}
 \Vfull(\mu)=\max_{A\in\mathfrak A(\mu)}\mathcal F(m,A).
\end{equation}
All relaxed optimizers have the same density \(a_*\) with respect to \(m\). Every optimal martingale satisfies
\[
 \alpha_t=a_*(t,M_t)\quad dt\,d\Pp\text{-almost everywhere}.
\]
Its expected singular continuous bracket flux and jump-chord flux are singular to \(m\). The matrix
\begin{equation}\label{gen-eq:defect-intro}
 \Gamma=\int xx^{\mathsf T}\,(\mu_T-\mu_0)(dx)-\int a_*\,dm
\end{equation}
is positive semidefinite and equals the total singular covariance of every optimizer. The global value has an It\^o optimizer if and only if \(\Gamma=0\); in that case every optimizer is an It\^o martingale.
\end{maintheorem}

The density \(a_*\) is unique even when singular fluxes and optimal path laws are not. The inverse-Hessian dual in Theorem~\ref{gen-thm:duality} determines the same value using only the prescribed curve. Theorem~\ref{gen-thm:defect} identifies the concentration of every maximizing sequence of covariance densities whenever it approaches this global value.

\begin{maintheorem}[Attainment in dimension one and failure in every higher dimension]\label{thm:main}
Every square-integrable It\^o-feasible curve on \(\R\) has a unique relaxed covariance measure, and that measure is diffuse relative to \(m\). Its values satisfy \(\Vito(\mu)=\Vfull(\mu)\), and every unrestricted optimizer is an It\^o martingale.

For each \(d\ge2\), there is an It\^o-feasible curve supported in \(\overline B(0,2)\), affine in time and hence Lipschitz in total variation, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its interior density is independent of time and positive Lebesgue-almost everywhere. Its remaining mass consists of finitely many interior atoms and a measure on the outer sphere.
\item Its It\^o value \(V=\Vito(\mu)>0\) equals \(\Vfull(\mu)\). Every continuous martingale has strictly smaller action, including martingales with singular continuous brackets. An explicit optimizer has at most one jump.
\item For a constant \(Z>2\) and a specified field \(\ad\), every maximizing sequence of feasible covariance fields satisfies
\begin{align}
 a_n&\longrightarrow\ad\quad\hbox{in }dt\,\mu_t(dx)\hbox{-measure},\label{eq:main-measure}\\
 \int a_n\,dm-\int\ad\,dm&=\frac{e_1e_1^\top}{Z},\qquad
 \int(\sqrt{a_n}-\sqrt{\ad})^2\,dm
 \longrightarrow\frac{e_1e_1^\top}{Z}.\label{eq:main-matrix}
\end{align}
Here \(m(dt,dx)=dt\,\mu_t(dx)\), and the last convergence is entrywise.
\item The covariance measures \(a_n m\) converge weakly to a unique matrix measure \(\Ast\). Its singular part is a nonzero positive rank-one flux on \([-e_1,e_1]\), of trace mass \(1/Z\). This \(\Ast\) is the unique optimizer of the relaxed positive-matrix-measure problem.
\end{enumerate}
\end{maintheorem}

The entire relaxed matrix measure is unique in this construction,
although uniqueness of an optimal path law is not asserted.
The main example is proved in Sections~\ref{sec:setup}--\ref{sec:jumps}.
Its covariance concentration is spatial: the expected covariance
increment has a constant density in physical time.
\begin{maintheorem}[Dense maturity grids and continuous path laws]\label{thm:main-grid}
For the curve in Theorem~\ref{thm:main}, let \(\Pi_n\) be any partitions of \([0,1]\) whose mesh tends to zero. Concatenate the optimal two-endpoint stretched Brownian motions between consecutive prescribed laws, and denote the resulting martingale and action by \(M^n\) and \(V_n\). Then
\[
 V_n\longrightarrow V,\qquad
 \sup_{0\le t\le1}W_2(\law(M_t^n),\mu_t)
 \le 4\sqrt{\frac{|\Pi_n|}{Z}}\longrightarrow0.
\]
Their covariance measures converge to \(\Ast\).

The laws of \(M^n\) have no weakly convergent subsequence on
\(C([0,1];\R^d)\) with its uniform topology. The same statement holds for every sequence of exact-marginal continuous martingales whose action tends to \(V\), including singular continuous brackets.
\end{maintheorem}

\begin{table}[ht]
\caption{The main conclusions and the hypotheses that determine their scope.}
\label{tab:results}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}X>{\raggedright\arraybackslash}p{.15\textwidth}@{}}
\toprule
Question&Conclusion&Result\\
\midrule
General attainment&Every \(W_2\)-continuous \(\cP_2\) peacock has an optimal c\`adl\`ag martingale and an attained closest-Brownian cost.&\ref{gen-thm:attainment}\\[3pt]
Exact relaxation and dual&An attained positive matrix-measure problem and an inverse-Hessian infimum give the same value.&\ref{gen-thm:relaxation}, \ref{gen-thm:duality}\\[3pt]
Common covariance&One occupation density is shared by all optimizers. Its missing covariance characterizes It\^o attainment.&\ref{gen-thm:defect}\\[3pt]
Scalar curves&For an It\^o-feasible scalar curve, the entire relaxed covariance is unique and diffuse; every unrestricted optimizer is It\^o.&\ref{thm:scalar}\\[3pt]
Necessary jumps&In every \(d\ge2\), an affine compact It\^o-feasible curve has an explicit one-jump optimizer and no continuous optimizer.&\ref{thm:value}, \ref{thm:jump}\\[3pt]
Covariance concentration&The example has one entire relaxed flux; every It\^o maximizing sequence loses exactly \(e_1e_1^{\mathsf T}/Z\) in its square-root limit.&\ref{thm:relaxed}, \ref{thm:concentration}\\[3pt]
Maturity refinement&All vanishing-mesh grids recover the value. For the example, both covariance fluxes converge and continuous path compactness fails.&\ref{gen-thm:grids}, \ref{thm:grid}, \ref{thm:path}\\[3pt]
Gaussian rigidity&For absolutely continuous covariance curves, an exact pseudoinverse deficit and covariance-tail bounds control entire paths.&\ref{thm:envelope}, \ref{thm:covpath}\\[3pt]
Analytic regularization&Everywhere positive analytic marginal densities preserve the limiting value and the loss of continuous-path compactness.&\ref{gen-thm:analytic-instability}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Prior work and the structure of the proof}

The two-endpoint existence, uniqueness and Brownian-coupling
interpretation are due to Backhoff-Veraguas, Beiglb\"ock, Huesmann and
K\"allblad~\cite{BBHK}. Huesmann and Trevisan~\cite{HT} develop the
Eulerian theory for martingale transport with superlinear covariance
costs. Trevisan's superposition theorem~\cite[Theorem~2.5]{Trevisan}
turns the integrable covariance fields constructed below into diffusion
realizations. The square-root action has zero recession reward, so
superlinear-cost existence does not settle its full-marginal optimum.

Compactness of martingale laws in weak path topologies is classical.
Meyer and Zheng~\cite{MZ} establish convergence-in-measure compactness
for bounded families of quasimartingales. Guo, Tan and
Touzi~\cite[Lemma~3.7 and Proposition~3.15]{GTT} prove compactness,
existence and finite-marginal approximation for continuous-time
martingale transport on Skorokhod space. Our proof works on a countable
dense time set and retains the common-filtration Brownian constraint.
The terminal covariance then identifies the square-root reward,
arbitrary-grid values and closest-Brownian optimizer.

The covariance-measure argument identifies the exact stochastic
relaxation, its common absolutely continuous density and its singular
covariance defect. This value identity does not require every feasible
matrix flux to have a martingale realization;
Proposition~\ref{gen-prop:nonrealization} gives a concrete failure.
The sharp covariance bound is accompanied by an exact local-in-time
pseudoinverse identity and quantitative path estimates with covariance
tails, extending the quadratic mechanism in~\cite{Covariance}.

The necessary-jump example uses a convex potential whose Hessian has a
one-dimensional kernel on a finite segment and is positive definite
elsewhere. Its inverse-Hessian diffusion avoids that segment and
produces a diffuse occupation flux \(Q_0\). A triangular segment flux
\(S\) changes the marginal evolution and contributes no reward to the
calibrating Hessian. Exact source-balanced recovery produces It\^o
models of the same curve with values approaching the relaxed optimum.
The remaining covariance is realized by one jump, and the polarity
argument excludes every continuous optimizer.

In dimension one, the full marginal curve fixes an integrable
covariance field. Forde~\cite{Forde} uses conditional Jensen inequalities
to identify scalar full-marginal volatility extrema. We give the
distributional uniqueness proof under square-integrable It\^o
feasibility, which locates the dimension threshold in
Theorem~\ref{thm:main}. Uniqueness of a covariance field does not by
itself imply uniqueness of a martingale law.

The programme begins with the transport and Bass results in the
September preprint~\cite{Ercan}. The companion~\cite{FMC} gives an exact
marginal-only It\^o feasibility criterion, covariance selection under
superlinear budgets, a covariance flow preserving all marginals and
smooth strong Markov nonidentification. The quantitative budget gap in
Theorem~\ref{thm:budget} shows why a common integrability constraint
matters. The compact one-point Bass recovery used here is proved
directly in Lemma~\ref{lem:bass-density}.

Theorem~A.1 of Beiglb\"ock, Hasenbichler, Pammer and
Tissot-Daguette~\cite{SKR} proves convergence to a prescribed smooth
uniformly nondegenerate stochastic local volatility model under its
regularity and initial-density assumptions. Theorem~3.3 of
Marini~\cite{Marini} gives quantitative approximation under finite
calibration constraints. Our refinement theorem determines the
unrestricted full-curve value and its stochastic limit; the necessary-jump
example identifies a case in which continuous-path convergence fails.
General marginal and Markov existence have further restrictions,
including those established by Pammer, Robinson and
Schachermayer~\cite{PRS}.
\section{Brownian couplings and compactness}\label{gen-sec:compactness}

\subsection{The linear terminal objective}

\begin{lemma}[Brownian realization of the rewarded bracket]\label{gen-lem:polar}
Let \(M\) be a square-integrable c\`adl\`ag martingale on \([0,T]\). Then
\begin{equation}\label{gen-eq:polar}
 \cJ(M)=\max_W\E[M_T\cdot W_T],
\end{equation}
where the maximum permits enlargement of the underlying probability space and ranges over standard Brownian motions in a common filtration preserving the martingale property of \(M\).
\end{lemma}
\begin{proof}
Write the continuous local martingale part as \(M^c\). The predictable Lebesgue decomposition of its bracket supplies a predictable set carrying the time-singular part and of zero Lebesgue measure on almost every path. Integration over this set and its complement gives orthogonal continuous local martingales \(M^s,M^a\) with
\[
 M^c=M^s+M^a,\qquad d\langle M^a\rangle_t=\alpha_tdt.
\]
The purely discontinuous part is orthogonal to every continuous martingale. Adjoin an independent \(d\)-dimensional Brownian motion \(B\), let \(P_t\) be the orthogonal projection onto \(\ran\alpha_t\), and set
\[
 W_t=\int_0^t(\alpha_s^\dagger)^{1/2}\,dM^a_s
       +\int_0^t(I-P_s)\,dB_s.
\]
Its bracket is \(tI\), so L\'evy's characterization makes it Brownian in the enlarged filtration. The first integral is well defined because its bracket is \(\int P_sds\). Its cross-bracket with \(M\) is \(\int\alpha_s^{1/2}ds\). Square-integrability and the product formula give
\[
 \E[M_T\cdot W_T]=\E\tr[M,W]_T=\cJ(M).
\]
The initial term has expectation zero because \(W\) is independent of the initial sigma-algebra.

Conversely, for any admissible \(W\), the cross-bracket has a time density \(\beta_t\). The Kunita--Watanabe inequality, or positivity of the joint bracket, gives
\[
 \begin{pmatrix}\alpha_t&\beta_t\\\beta_t^{\mathsf T}&I\end{pmatrix}\succeq0,
 \qquad \beta_t\beta_t^{\mathsf T}\preceq\alpha_t.
\]
The singular continuous part has zero cross-bracket with Brownian motion. The contraction factorization \(\beta_t=\alpha_t^{1/2}C_t\), \(\|C_t\|\le1\), implies \(\tr\beta_t\le\tr\alpha_t^{1/2}\). Integrating proves the upper bound in \eqref{gen-eq:polar}.
\end{proof}

\subsection{Uniform integrability from the terminal marginal}

\begin{lemma}[Compactness of compatible laws on a dense set]\label{gen-lem:compact}
Let \(D\subset[0,T]\) be countable and dense, with \(0,T\in D\). Joint laws of \((X_t)_{t\in D}\) and a continuous Brownian path \(W\), with fixed \(X\)-marginals \(\mu_t\), are compact when the following identities are imposed:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(X\) is a martingale on \(D\) in the joint past of \((X,W)\);
\item each Brownian increment after a time \(s\in D\) is independent of that joint past.
\end{enumerate}
The class is nonempty. Its elements extend to c\`adl\`ag martingales with all the prescribed marginals and Brownian motion in a common usual filtration. On this class, \(\E[X_T\cdot W_T]\) is continuous.

The sequential compactness and closedness assertions also hold for varying marginal curves converging uniformly in \(W_2\), and for grid-constrained martingales whose marginal laws converge uniformly in \(W_2\) to \(\mu\).
\end{lemma}
\begin{proof}
Work on the Polish product \((\R^d)^D\times C([0,T];\R^d)\). Fixed coordinate marginals and fixed Wiener measure give tightness. For the varying cases, it is enough that the terminal laws form a relatively compact family in \(W_2\). Every earlier coordinate is dominated in convex order by its terminal law. For any such coordinate \(X\) and terminal variable \(Y\), convexity gives
\begin{equation}\label{gen-eq:tailUI}
 \E[|X|^2\one_{\{|X|>R\}}]
 \le4\E[(|X|-R/2)_+^2]
 \le4\E[(|Y|-R/2)_+^2].
\end{equation}
The right side tends to zero uniformly over the terminal family. This proves both coordinate tightness and uniform square-integrability.

To express (i), use \(\E[(X_t-X_s)f]=0\), where \(f\) ranges over bounded continuous cylinder functions of coordinates at times at most \(s\). Uniform integrability makes these identities closed under weak convergence. Brownian compatibility is expressed by the bounded identities
\begin{equation}\label{gen-eq:browniancompat}
 \E\big[f\,e^{iu\cdot(W_t-W_s)}\big]
       =e^{-(t-s)|u|^2/2}\E f.
\end{equation}
They are closed as well. A monotone-class argument recovers the full joint sigma-algebras. A finite collection of these conditions involves only finitely many martingale times. Strassen's theorem~\cite{Strassen} and successive gluing give the required finite martingale; an independent Brownian motion satisfies all reference constraints. The remaining coordinates can be filled independently with their prescribed laws. The finite-intersection property in the compact class with fixed coordinate marginals now proves nonemptiness of the full compatible class.

Doob's upcrossing inequality on \(D\), applied to each coordinate and its negative, gives almost-sure left and right limits. Doob's maximal inequality, followed by the uniform second-moment bound, makes these limits finite. For \(s<t\) in \(D\),
\begin{equation}\label{gen-eq:L2increments}
 \E|X_t-X_s|^2=e(t)-e(s).
\end{equation}
The continuity of \(e\) shows that right limits agree with the original variables at every time of \(D\), including zero. Define \(M_t\) by right limits elsewhere and retain \(X_T\) at the terminal time. This gives a c\`adl\`ag version with law \(\mu_t\) at every time, since \(\mu\) is continuous in \(W_2\). Passing in the martingale and independence identities extends them to arbitrary times. Replacing the natural joint filtration by its right-continuous completion preserves them: approximate \(s\) from above, use \eqref{gen-eq:L2increments} and continuity of \(W\), and then reverse martingale convergence. This proves the common-filtration assertion.

Finally, \(X_T\cdot W_T\) is uniformly integrable. Indeed \(\{|X_T||W_T|>K\}\) is contained in the union of \(\{|X_T|>\sqrt K\}\) and \(\{|W_T|>\sqrt K\}\); Cauchy--Schwarz bounds the two contributions by the corresponding square-tail moments times fixed second-moment bounds. Weak convergence and truncation therefore preserve its expectation. The same argument applies to a \(W_2\)-compact family of terminal laws. The varying cases now follow by the same closure and regularization argument.
\end{proof}

\begin{theorem}[General c\`adl\`ag attainment]\label{gen-thm:attainment}
For every curve \(\mu\) under the standing assumptions, the supremum in \eqref{gen-eq:value} is attained. Moreover
\[
 0\le\Vfull(\mu)\le\sqrt{dTE},
\]
and the minimum in \eqref{gen-eq:brownian-cost} is attained.
\end{theorem}
\begin{proof}
Maximize the continuous linear functional \(\E[X_T\cdot W_T]\) on the nonempty compact compatible class of Lemma~\ref{gen-lem:compact}. Its maximizing law has the asserted c\`adl\`ag extension. Lemma~\ref{gen-lem:polar} identifies this maximum with \(\Vfull(\mu)\): every martingale can be coupled to attain its reward, while every compatible pair has terminal covariance at most that reward. Thus a maximizing compatible pair has \(\cJ(M)=\Vfull(\mu)\).

The upper bound follows from Cauchy--Schwarz and \(\E\tr[M]_T=E\). For every compatible pair,
\[
 \E\tr[M-W]_T=E+dT-2\E[M_T\cdot W_T].
\]
The maximizing pair therefore also attains the displayed minimum.
\end{proof}

\begin{proposition}[Upper semicontinuity in the full curve]\label{gen-prop:usc}
If \(\sup_tW_2(\mu_t^n,\mu_t)\to0\), with every curve continuous and increasing in convex order, then
\begin{equation}\label{gen-eq:usc}
 \limsup_{n\to\infty}\Vfull(\mu^n)\le\Vfull(\mu).
\end{equation}
Every convergent subsequence of optimally coupled models whose values tend to \(\Vfull(\mu)\) has an optimal limit.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{gen-lem:compact} to maximizing pairs along a subsequence realizing the upper limit. The terminal covariance converges to the reward of a compatible limiting pair, which is at most \(\Vfull(\mu)\). If the values converge to that upper bound, equality makes the limit optimal.
\end{proof}

\section{Arbitrary maturity grids and path-space limits}\label{gen-sec:grids}

\begin{lemma}[The value with finitely many maturities]\label{gen-lem:gridvalue}
Among all c\`adl\`ag martingales constrained only at the times of \(\Pi\), the maximal action is \(V_\Pi(\mu)\). It is attained by concatenating the optimal endpoint stretched Brownian motions.
\end{lemma}
\begin{proof}
On an interval \([s,t]\), a compatible Brownian increment has law \(N(0,(t-s)I)\) independently of the initial sigma-algebra. Conditional on \(M_s=x\), its covariance with \(M_t\) is at most the maximal Gaussian covariance of the conditional terminal law. Optimizing the conditional terminal laws subject to the martingale and marginal constraints gives the static weak-transport formulation of the endpoint MBB value~\cite[Theorem~2.2]{BBHK}, with factor \(\sqrt{t-s}\). Lemma~\ref{gen-lem:polar} therefore bounds the action on each interval by its term in \eqref{gen-eq:partition}.

The endpoint theorem attains each term with a continuous stretched Brownian motion. Disintegrate its path law given the initial state and concatenate the resulting kernels at the prescribed maturities. Independent fresh Brownian increments at each step preserve the common-filtration condition. Both action and terminal cross-covariance add over the intervals, so the upper bound is attained.
\end{proof}

\begin{theorem}[All vanishing-mesh limits]\label{gen-thm:grids}
Let \(|\Pi_n|\to0\) and let \(M^n\) be the concatenated endpoint optimizers. Then \eqref{gen-eq:allpartitions} holds. If
\[
 \omega_e(\delta)=\sup_{|t-s|\le\delta}|e(t)-e(s)|,
 \qquad
 \omega_\mu(\delta)=\sup_{|t-s|\le\delta}W_2(\mu_t,\mu_s),
\]
then
\begin{equation}\label{gen-eq:gridmarginals}
 \sup_tW_2(\law(M_t^n),\mu_t)
 \le\sqrt{\omega_e(|\Pi_n|)}+\omega_\mu(|\Pi_n|).
\end{equation}
The joint optimal Brownian couplings are relatively compact in law for convergence in measure on time, with both endpoints retained; every cluster point is optimal for the full curve.
\end{theorem}
\begin{proof}
If \(a\le t\le b\) are consecutive grid times, the martingale isometry gives
\[
 W_2^2(\law(M_t^n),\mu_a)
 \le\E|M_t^n-M_a^n|^2
 \le e(b)-e(a).
\]
The triangle inequality proves \eqref{gen-eq:gridmarginals}. All terminal laws are \(\mu_T\), so Lemma~\ref{gen-lem:compact} supplies compatible subsequential limits with the full marginal curve. Their terminal covariance is the limit of the grid values. Every grid value is at least \(\Vfull(\mu)\), since its feasible class includes every full-marginal competitor. The limiting compatible pair has covariance at most \(\Vfull(\mu)\). These inequalities give convergence of every subsequence of values, optimality of every cluster point, and the infimum formula.

For completeness, the weak path topology follows directly from a deterministic step approximation. Choose finite partitions \(\Delta\subset D\) of mesh \(\delta\), and let \(S_\Delta M\) retain the value at the left endpoint of each interval. For any square-integrable martingale of total expected bracket at most \(K\),
\begin{equation}\label{gen-eq:stepestimate}
 \E\int_0^T|M_t-S_\Delta M_t|^2dt
 \le \delta K.
\end{equation}
Indeed the integral over \([a,b)\) is at most \((b-a)(\E|M_b|^2-\E|M_a|^2)\), and summation telescopes. Keep \(M_0,M_T\) as separate coordinates. For fixed \(\Delta\), convergence follows from finite-dimensional convergence on \(D\). Letting \(\delta\downarrow0\) in \eqref{gen-eq:stepestimate} gives the converging-together argument on the Polish space of measurable paths modulo almost-everywhere equality, endowed with
\[
 d_0(f,g)=\int_0^T(1\wedge|f(t)-g(t)|)dt.
\]
The same estimate applies to Brownian motion; its fixed Wiener law also permits retaining its uniform topology. The limiting representative is the c\`adl\`ag martingale obtained in Lemma~\ref{gen-lem:compact}. On c\`adl\`ag paths this is the convergence-in-measure topology of Meyer and Zheng~\cite{MZ}, augmented by endpoint evaluation. The argument proves no \(J_1\) or \(M_1\) assertion.
\end{proof}

The requirement of convergence in a weak path topology is substantive. For the necessary-jump curve in Theorem~\ref{thm:main}, the same grid sequence has no weakly convergent subsequence in the uniform topology on continuous paths, whereas Theorem~\ref{gen-thm:grids} provides optimal c\`adl\`ag cluster points in the stated topology.

\section{One optimizer for every deterministic time weight}\label{gen-sec:weights}

\begin{theorem}[The optimal reward density]\label{gen-thm:weights}
There is a unique nonnegative \(v_\mu\in L^1([0,T])\) such that every optimal martingale satisfies
\[
 \E\tr\sqrt{\alpha_t}=v_\mu(t)\quad\text{for almost every }t.
\]
Every competing martingale \(N\) satisfies
\begin{equation}\label{gen-eq:pointwise-optimal}
 \E\tr\sqrt{\alpha_t^N}\le v_\mu(t)
 \quad\text{for almost every }t.
\end{equation}
Thus one and the same optimal martingale attains
\begin{equation}\label{gen-eq:weightedvalue}
 \sup_N\E\int_0^T w(t)\tr\sqrt{\alpha_t^N}\,dt
     =\int_0^T w(t)v_\mu(t)\,dt
\end{equation}
for every nonnegative measurable deterministic weight \(w\). If \(e'_{\ac}\) is the density of the absolutely continuous part of the increasing function \(e\), then
\[
 v_\mu(t)^2\le d\,e'_{\ac}(t)\quad\text{almost everywhere}.
\]
Every optimizer restricts to an optimizer on each deterministic subinterval.
\end{theorem}
\begin{proof}
Write \(\Vfull_{[r,t]}\) for the value of the restricted curve on its physical time interval. Restriction gives
\[
 \Vfull_{[r,t]}\le\Vfull_{[r,s]}+\Vfull_{[s,t]}.
\]
For the reverse inequality, concatenate optimal laws on the two intervals by disintegrating the second law given its initial state. The endpoint distribution matches, and independent continuation given that state preserves the martingale property. The reward adds, proving equality.

If a global optimizer failed to be optimal on one subinterval, replacing its restriction there and concatenating the remaining conditional path laws would increase the total reward. Hence every restriction is optimal. Fix one global optimizer \(M_*\) and set \(v_\mu(t)=\E\tr\sqrt{\alpha_t^{M_*}}\). Every other competitor has reward on each interval at most the integral of \(v_\mu\) over that interval. Lebesgue differentiation, first using intervals with rational endpoints, proves \eqref{gen-eq:pointwise-optimal}. Applying the same argument in both directions to two optimizers proves uniqueness of the density. Integration gives \eqref{gen-eq:weightedvalue}; monotone truncation permits unbounded weights, with extended nonnegative values.

On each interval \([s,t]\), Cauchy--Schwarz gives
\[
 \int_s^t v_\mu(r)dr\le\sqrt{d(t-s)(e(t)-e(s))}.
\]
Differentiate at common Lebesgue points of \(v_\mu\) and the absolutely continuous part of \(de\). This proves the final bound, including the case where \(de\) has a singular component.
\end{proof}

\begin{corollary}[Changes of physical time]\label{gen-cor:timechange}
Let \(\theta:[0,H]\to[0,T]\) be an increasing \(C^1\) bijection whose derivative is bounded above and below by positive constants. The map \(M\mapsto(M_{\theta(t)})_{0\le t\le H}\) transports the full set of optimizers for \(\mu\) onto the full set of optimizers for \((\mu_{\theta(t)})_t\). Their optimal reward density is
\[
 v_{\mu\circ\theta}(t)=\sqrt{\theta'(t)}\,v_\mu(\theta(t)).
\]
\end{corollary}
\begin{proof}
The absolutely continuous bracket density transforms as \(\alpha_{\theta(t)}\theta'(t)\), while the bi-Lipschitz time change preserves singularity of the other part. Change variables in the objective and apply Theorem~\ref{gen-thm:weights} to the resulting strictly positive bounded deterministic weight. Conversely, an optimizer for that weight must have the same reward density almost everywhere by \eqref{gen-eq:pointwise-optimal}, so it is also an unweighted optimizer. Apply the inverse time change.
\end{proof}


\section{Covariance measures and the exact stochastic relaxation}
\label{gen-sec:relaxation}

Throughout the remaining sections, \(\mu:[0,T]\to\mathcal P_2(\R^d)\)
is continuous in \(W_2\) and increasing in convex order. Put
\[
 m(dt,dx)=dt\,\mu_t(dx),\qquad
 K=\int xx^\top\,\mu_T(dx)-\int xx^\top\,\mu_0(dx),
 \qquad E=\tr K.
\]
The common mean makes \(K\) the covariance increment. The test space
\(\mathscr T_2\) consists of \(C^{1,2}\) functions on
\([0,T]\times\R^d\) with bounded continuous spatial Hessian and, for
some constant depending on the test,
\[
 |\psi(t,x)|+|\partial_t\psi(t,x)|\le C(1+|x|^2),
 \qquad |\nabla_x\psi(t,x)|\le C(1+|x|).
\]
Define
\[
 L_\mu(\psi)=\mu_T(\psi(T,\cdot))-
 \mu_0(\psi(0,\cdot))-\int\partial_t\psi\,dm.
\]
A feasible covariance measure is a finite positive semidefinite matrix
measure \(A\) on \([0,T]\times\R^d\) such that
\begin{equation}\label{gen-eq:measure-FP}
 \int D_x^2\psi:dA=2L_\mu(\psi)
 \qquad(\psi\in\mathscr T_2).
\end{equation}
Write \(\mathfrak A(\mu)\) for this class. Spatial cutoff approximations
show that the definition is unchanged if one first imposes the equation
for spatially compact tests and separately requires finite trace mass.
Indeed all extra Hessian terms are bounded and supported outside growing
balls; their integrals against a finite covariance measure vanish. The
terms involving \(\mu\) converge by uniform integrability of the second
moments of a \(W_2\)-compact curve.

For a finite positive scalar measure \(\lambda\) and a finite positive
matrix measure \(B\) on a Polish space, set
\begin{equation}\label{gen-eq:affinity}
 \mathcal F(\lambda,B)
   =\int\tr\sqrt{b}\,d\lambda,
 \qquad B=b\lambda+B^\perp.
\end{equation}
The singular part has zero reward. The definition is independent of the
chosen dominating measure: if \(r=d\lambda/d\xi\) and \(C=dB/d\xi\),
then \(\mathcal F(\lambda,B)=\int\sqrt r\,\tr\sqrt C\,d\xi\).

\begin{lemma}[The action on pairs of measures]\label{gen-lem:affinity}
The functional \(\mathcal F\) is jointly concave, positively homogeneous,
and upper semicontinuous for simultaneous narrow convergence of its two
arguments. It has the variational formula
\begin{equation}\label{gen-eq:affinity-dual}
 \mathcal F(\lambda,B)=
 \inf_H\frac12\left\{\int H:dB+
                         \int\tr H^{-1}\,d\lambda\right\},
\end{equation}
where \(H\) ranges over bounded continuous positive definite matrix
fields whose inverse is bounded. If \(P\) is a Markov kernel, acting
entrywise on matrix measures, then
\begin{equation}\label{gen-eq:affinity-kernel}
 \mathcal F(P\lambda,PB)\ge\mathcal F(\lambda,B).
\end{equation}
Moreover,
\begin{equation}\label{gen-eq:affinity-bound}
 \mathcal F(\lambda,B)
 \le\sqrt{d\,\lambda(X)\,\tr B(X)}.
\end{equation}
\end{lemma}

\begin{proof}
For a scalar \(r\ge0\) and a positive matrix \(C\),
\[
 \sqrt r\,\tr\sqrt C
  =\inf_{H\succ0}\frac12\{\tr(HC)+r\tr H^{-1}\}.
\]
For positive definite \(C\) and \(r>0\), the minimizer is
\(H=\sqrt r\,C^{-1/2}\); the boundary cases follow by limits. The formula
shows joint concavity and homogeneity. Integrate relative to
\(\xi=\lambda+\tr B\). To justify the continuous-field infimum in
\eqref{gen-eq:affinity-dual}, first restrict \(H\) to
\(n^{-1}I\preceq H\preceq nI\). Measurable spectral minimization gives
the pointwise infimum, and these constrained infima decrease to the
displayed integrand. Their costs are bounded by the integrable cost of
\(H=I\). For each fixed \(n\), Lusin's theorem approximates a measurable
minimizer on a compact set of arbitrarily large \(\xi\)-measure by a
continuous field. Extend its entries continuously and project onto the
closed convex matrix interval \([n^{-1}I,nI]\). The extension stays in that
interval, so both terms of its cost converge by boundedness. This proves
the formula. Each cost on its right is continuous under simultaneous
narrow convergence. Their infimum is upper semicontinuous.

For \eqref{gen-eq:affinity-kernel}, write \(B=b\lambda+B^\perp\) and
first discard \(PB^\perp\), which can only decrease the reward. Relative
to the joint measure \(\lambda(dx)P(x,dy)\), the density of
\(P(b\lambda)\) with respect to \(P\lambda\) is the conditional mean of
\(b(x)\) given \(y\). Conditional concavity of \(\tr\sqrt{\cdot}\)
therefore gives the inequality. Finally
\(\tr\sqrt b\le\sqrt{d\tr b}\); Cauchy--Schwarz proves
\eqref{gen-eq:affinity-bound}.
\end{proof}

\begin{lemma}[Compactness of feasible covariance measures]
\label{gen-lem:flux-compactness}
The class \(\mathfrak A(\mu)\) is nonempty and narrowly compact. Every
member satisfies
\begin{equation}\label{gen-eq:matrix-mass}
 \int dA=K.
\end{equation}
Its trace time marginal is the Stieltjes measure
\(d\mu_t(|x|^2)\), which has no atoms. Uniformly over this class,
\begin{equation}\label{gen-eq:flux-tail}
 \int_{[0,T]\times\{|x|>2R\}}\tr dA
 \le 4\int (|x|-R)_+^2\,\mu_T(dx).
\end{equation}
\end{lemma}

\begin{proof}
Theorem~\ref{gen-thm:attainment} supplies a square-integrable
c\`adl\`ag martingale with marginals \(\mu\). Its expected continuous
bracket and jump-chord measures, defined below, give a member of
\(\mathfrak A(\mu)\). Quadratic spatial tests give
\eqref{gen-eq:matrix-mass}. Multiplying them by smooth time functions
identifies the complete matrix time marginal with the distributional
derivative of \(\mu_t(xx^\top)\). The scalar trace is the derivative of a
continuous nondecreasing function, so it has no atoms, including at the
two endpoints.

Here is a tail estimate which also rules out covariance escaping to
infinity. Choose a smooth function \(\chi\) with \(0\le\chi\le1\),
\(\chi=0\) on \(( -\infty,0]\), and \(\chi=1\) on \([1/2,\infty)\).
For \(r>R\), define
\[
 q_R(r)=4\int_R^r(r-u)\chi((u-R)/R)\,du,
\]
and put \(q_R(r)=0\) for \(r\le R\). As a radial function of \(x\),
it is smooth and convex, satisfies
\(0\preceq D^2q_R\preceq4I\), and obeys
\[
 q_R(x)\le2(|x|-R)_+^2,
 \qquad D^2q_R(x)\succeq I\quad(|x|\ge2R).
\]
The last assertion follows from \(q_R''=4\) and
\(q_R'(r)\ge4(r-3R/2)\ge r\) for \(r\ge2R\).
Testing \eqref{gen-eq:measure-FP} with \(q_R\), and dropping the
nonnegative initial term, proves \eqref{gen-eq:flux-tail}.

The total trace is fixed and the right side of
\eqref{gen-eq:flux-tail} tends to zero. Thus the positive matrix measures
are uniformly tight and have uniformly bounded mass. Every narrow limit
is positive and retains all the constraints because the test Hessians
are bounded and continuous. This proves compactness.
\end{proof}

For a square-integrable c\`adl\`ag martingale \(M\), let
\(M^c\) be its continuous martingale part and define
\begin{align}
 A_M^c(B)&=\E\int_0^T\mathbf1_B(t,M_{t-})\,d\langle M^c\rangle_t,
                  \label{gen-eq:continuous-measure}\\
 A_M^j(B)&=2\E\sum_{0<t\le T}\int_0^1(1-s)
       \mathbf1_B(t,M_{t-}+s\Delta M_t)
       \Delta M_t\Delta M_t^\top\,ds.
                  \label{gen-eq:chord-measure}
\end{align}
Their trace masses add to \(E\). Taylor's formula and It\^o's formula
give \(A_M^c+A_M^j\in\mathfrak A(\mu)\). The tests in
\(\mathscr T_2\) are justified by localization: their gradients have
linear growth, the martingale is square-integrable, and all Taylor
remainders are bounded by a constant times squared jumps. In this
localization, the stopped quadratic values are uniformly integrable,
because \(|M_\tau|^2\le\E[|M_T|^2\mid\mathcal F_\tau]\).
The bounded-Hessian bracket terms and the time-derivative integrals
are dominated by integrable random variables. Thus the expected It\^o
identity requires no fourth-moment assumption.

\begin{theorem}[Exact Eulerian and stochastic relaxation]
\label{gen-thm:relaxation}
The full-marginal value satisfies
\begin{equation}\label{gen-eq:relaxation-value}
 \Vfull(\mu)=\max_{A\in\mathfrak A(\mu)}\mathcal F(m,A).
\end{equation}
Both the stochastic maximum and this covariance-measure maximum are
attained. Equality concerns the optimal values; an individual feasible
covariance measure need not be the combined continuous and jump-chord
flux of a martingale with the prescribed marginals.
\end{theorem}

\begin{proof}
For a stochastic competitor, write
\(d\langle M^c\rangle_t=\alpha_tdt+dC_t^s\), and let
\(\bar\alpha(t,x)=\E[\alpha_t\mid M_t=x]\). The measure
\(A_M^c+A_M^j\) dominates \(\bar\alpha m\). Conditional concavity and
monotonicity of the square root yield
\begin{equation}\label{gen-eq:stochastic-eulerian-chain}
 \cJ(M)\le\mathcal F(m,\bar\alpha m)
       \le\mathcal F(m,A_M^c+A_M^j).
\end{equation}
This proves the stochastic upper bound. Compactness and
Lemma~\ref{gen-lem:affinity} give a maximizer on the right side of
\eqref{gen-eq:relaxation-value}.

We prove the opposite inequality for every feasible \(A\). Extend
\(\mu_t\) constantly for \(t<0\) and \(t>T\), and extend \(A\) by zero
outside \([0,T]\). Let \(k_\delta\) be a smooth nonnegative probability
kernel supported in \([-\delta,\delta]\), and write \(\gamma_s\) for
the centered Gaussian density of covariance \(sI\). For
\(0<\delta<1/4\), \(\varepsilon>0\), and \(0\le t\le T\), put
\begin{align}
 \mu_t^{\delta,\varepsilon}
   &= (k_\delta*_{t}\mu)_t*_{x}\gamma_{\varepsilon(1+t)},
                    \label{gen-eq:mollified-marginals}\\
 Q_t^{\delta,\varepsilon}(x)
   &= (k_\delta*_{t}A)_t*_{x}\gamma_{\varepsilon(1+t)}(x)
        +\varepsilon\mu_t^{\delta,\varepsilon}(x)I.
                    \label{gen-eq:mollified-covariance}
\end{align}
The first line has an everywhere positive smooth spatial density.
Distributional differentiation, with the constant extensions at the
endpoints, gives
\[
 \partial_t\mu_t^{\delta,\varepsilon}
   =\tfrac12\operatorname{div}\operatorname{div}
                       Q_t^{\delta,\varepsilon}.
\]
There is no endpoint jump in the extended \(\mu\). The extra term in
\eqref{gen-eq:mollified-covariance} is precisely the heat contribution
from the increasing Gaussian variance. The field
\(a^{\delta,\varepsilon}=Q^{\delta,\varepsilon}/
\mu^{\delta,\varepsilon}\) is positive and has integrated trace at most
\(E+dT\varepsilon\). Trevisan's superposition theorem
\cite[Theorem~2.5]{Trevisan} therefore gives an It\^o martingale with
exactly these marginals and this field. No boundedness assumption on
\(a^{\delta,\varepsilon}\) is needed here.

We next verify convergence of the action, including the time boundary.
Restrict the extended occupation measure to
\([-\delta,T+\delta]\), keep the extended \(A\), and apply the Markov
kernel which adds an independent \(k_\delta\)-distributed time shift,
then a Gaussian spatial shift of variance
\(\varepsilon(1+t)\) at the output time. The output occupation measure
has time density one on \([0,T]\), at most one elsewhere, and mass
\(2\delta\) outside that interval. Its covariance measure has total
trace \(E\). Equations~\eqref{gen-eq:affinity-kernel} and
\eqref{gen-eq:affinity-bound} imply
\begin{equation}\label{gen-eq:mollified-action-lower}
 \mathcal F(m^{\delta,\varepsilon},
                Q^{\delta,\varepsilon}dt\,dx)
 \ge \mathcal F(m,A)-\sqrt{2d\delta E}.
\end{equation}
Adding the last positive term of
\eqref{gen-eq:mollified-covariance} can only increase the action.

As \(\delta,\varepsilon\downarrow0\), the two measures in the left
side converge narrowly to \((m,A)\). For the covariance measure,
restriction to \([0,T]\) loses no limiting mass because its time
marginal has no endpoint atoms. Lemma~\ref{gen-lem:affinity} gives the
matching upper bound. Hence
\begin{equation}\label{gen-eq:mollified-action-limit}
 \mathcal F(m^{\delta,\varepsilon},
               Q^{\delta,\varepsilon}dt\,dx)
       \longrightarrow\mathcal F(m,A).
\end{equation}
The marginal curves converge uniformly in \(W_2\). To see this, couple
the time mixture to \(\mu_t\) using the uniform \(W_2\)-continuity of
the constant extension, and then add the independent Gaussian; the
squared error from the latter is at most \(d\varepsilon(1+T)\).
Proposition~\ref{gen-prop:usc} now gives
\[
 \mathcal F(m,A)
 \le\limsup_{\delta,\varepsilon\downarrow0}
                    \Vfull(\mu^{\delta,\varepsilon})
 \le \Vfull(\mu).
\]
Together with \eqref{gen-eq:stochastic-eulerian-chain}, this proves
\eqref{gen-eq:relaxation-value}. Stochastic attainment is
Theorem~\ref{gen-thm:attainment}.
\end{proof}

\section{The exact inverse-Hessian dual}
\label{gen-sec:duality}

Let \(\mathscr C\subset\mathscr T_2\) consist of the potentials whose
spatial Hessian is uniformly positive definite: each \(\phi\in\mathscr C\)
has \(D_x^2\phi\succeq c_\phi I\) for a constant \(c_\phi>0\).
No common lower bound is imposed on this class.

\begin{theorem}[Full-marginal Hessian duality]\label{gen-thm:duality}
For every \(W_2\)-continuous square-integrable peacock,
\begin{equation}\label{gen-eq:hessian-dual}
 \Vfull(\mu)=\inf_{\phi\in\mathscr C}
  \left\{L_\mu(\phi)+
       \frac12\int\tr(D_x^2\phi)^{-1}\,dm\right\}.
\end{equation}
The infimum need not have a uniformly convex minimizing potential.
For any feasible \(A=a m+A^\perp\) and any \(\phi\in\mathscr C\), with
\(H=D_x^2\phi\), the exact dual deficit is
\begin{equation}\label{gen-eq:general-dual-deficit}
 \begin{split}
 &L_\mu(\phi)+\tfrac12\int\tr H^{-1}\,dm-
                         \mathcal F(m,A)\\
 &\quad=\frac12\int
    \|H^{1/2}a^{1/2}-H^{-1/2}\|_{\mathrm F}^2\,dm
        +\frac12\int H:dA^\perp.
 \end{split}
\end{equation}
\end{theorem}

\begin{proof}
The displayed deficit follows by expanding its square and applying
\eqref{gen-eq:measure-FP}. It proves weak duality. We give the
closedness argument for equality, because finite trace alone does not
prevent mass from escaping spatially.

Let \(Y=\R^{\mathscr T_2}\) have its product locally convex topology,
and let
\[
 \mathsf T(A)_\psi=\int D_x^2\psi:dA,\qquad
 p(y)=\inf\{-\mathcal F(m,A):A\succeq0,\ \mathsf T(A)=y\}.
\]
The infimum here is over all finite positive matrix measures, without
the Fokker--Planck constraint. The function \(p\) is proper and convex.
Indeed the coordinate corresponding to \(q(x)=|x|^2/2\) fixes the
total trace, so \eqref{gen-eq:affinity-bound} excludes the value
\(-\infty\). More explicitly, for every \(\lambda>0\),
\[
 p(y)\ge-\lambda y_q-\frac{dT}{4\lambda},
\]
with the inequality also valid outside the effective domain.

At \(y_\mu=2L_\mu\), this value function is lower semicontinuous.
To prove the assertion in the product topology, take a net of epigraph
points approaching \((y_\mu,c)\), and select corresponding covariance
measures with arbitrarily small errors in cost. Their traces are
eventually bounded by convergence of the \(q\) coordinate. For the
smooth convex tail tests used in Lemma~\ref{gen-lem:flux-compactness},
\[
 \limsup_i\int_{|x|>2R}\tr dA_i
 \le 2L_\mu(q_R)
 \le4\int(|x|-R)_+^2\,\mu_T(dx).
\]
A vague cluster subnet exists by the trace bound. The displayed
inequality prevents loss at infinity and makes this convergence narrow.
Its limit \(A\) retains all the test coordinates and lies in
\(\mathfrak A(\mu)\). Upper semicontinuity of \(\mathcal F\) gives
\(-\mathcal F(m,A)\le c\), hence \(p(y_\mu)\le c\).

Fenchel--Moreau duality therefore applies at this point, even though
only closedness at this particular source is needed. The continuous
dual of the product space consists of finite linear combinations of
coordinate functionals. Since \(\mathscr T_2\) is a vector space, each
combination is one test. Thus
\[
 p(y_\mu)=\sup_{\psi\in\mathscr T_2}
   \left\{2L_\mu(\psi)-
      \sup_{A\succeq0}\left[
         \int D_x^2\psi:dA+\mathcal F(m,A)\right]\right\}.
\]
Here the biconjugate is the lower semicontinuous convex closure of
\(p\); the preceding closedness at \(y_\mu\), and the displayed affine
minorant, identify its value there with \(p(y_\mu)\).

For a bounded continuous symmetric field \(G\), the inner conjugate
is infinite if \(G\) has a positive direction anywhere, because one
may place an arbitrarily large rank-one point measure in that
direction. If \(G\preceq0\), put \(B=-G\). The singular part contributes
at most zero, and pointwise spectral optimization of the absolutely
continuous part gives
\[
 \sup_{a\succeq0}\{-B:a+\tr\sqrt a\}
     =\tfrac14\tr B^{-1}.
\]
The right side is interpreted as infinity at a singular \(B\).
Integration ignores such points when they form an \(m\)-null set.
To justify interchange with the integral, use the bounded measurable
fields \(a_n=\tfrac14(B+n^{-1}I)^{-2}\). Their objective values increase
pointwise to the displayed conjugate, so monotone convergence applies.

Substituting this conjugate and putting \(\phi=-2\psi\) proves the
dual formula with nonnegative Hessians and this extended-valued inverse
convention. Replacing such a finite-cost \(\phi\) by
\(\phi+\varepsilon|x|^2/2\) increases its linear term by
\(\varepsilon E/2\) and decreases the inverse-Hessian term. Its Hessian
is uniformly positive. Let \(\varepsilon\downarrow0\). The infimum is
therefore unchanged when restricted to \(\mathscr C\).
Finally use Theorem~\ref{gen-thm:relaxation} to identify the primal
value with \(\Vfull(\mu)\).
\end{proof}

\section{The unique diffuse covariance and the missing energy}
\label{gen-sec:defect}

\begin{theorem}[Universal covariance selection and the exact defect]
\label{gen-thm:defect}
There is a unique positive semidefinite matrix field \(a_*\in L^1(m)\) such that
every relaxed optimizer has the form
\begin{equation}\label{gen-eq:optimizer-decomposition}
 A_*=a_*m+S_*,\qquad S_*\succeq0,\quad S_*\perp m.
\end{equation}
The singular measure \(S_*\) need not be unique. Every stochastic
optimizer has
\begin{equation}\label{gen-eq:optimal-ac-bracket}
 \alpha_t=a_*(t,M_t)\quad dt\,d\mathbb P\text{-almost everywhere},
\end{equation}
and the sum of its expected singular continuous bracket measure and
jump-chord measure is singular to \(m\).

The matrix
\begin{equation}\label{gen-eq:Gamma}
 \Gamma=K-\int a_*\,dm=\int dS_*\succeq0
\end{equation}
is independent of the optimizer. More precisely, its time-resolved
version is the positive matrix measure
\begin{equation}\label{gen-eq:Gamma-time}
 \boldsymbol\Gamma(dt)
   =d\mu_t(xx^\top)-
                 \left(\int a_*(t,x)\,\mu_t(dx)\right)dt.
\end{equation}
For every stochastic optimizer it equals the expected singular
continuous bracket plus the expected squared-jump measure. In
particular all optimal jumps lie in the fixed subspace
\(\operatorname{Ran}\Gamma\), and the orthogonal projection onto
\(\ker\Gamma\) is an It\^o martingale. The unrestricted stochastic optimum
is attained by an It\^o martingale if and only if \(\Gamma=0\). In that case every optimizer is an It\^o martingale.

If \(A_n=a_nm+S_n\in\mathfrak A(\mu)\) is any relaxed maximizing
sequence, then
\begin{equation}\label{gen-eq:universal-covariance-limit}
 a_n\longrightarrow a_*\quad\hbox{in }m\hbox{-measure},\qquad
 \sqrt{a_n}\rightharpoonup\sqrt{a_*}\quad\hbox{in }L^2(m).
\end{equation}
Every weak covariance-measure cluster point is an optimizer. If, in
addition, \(S_n=0\) for every \(n\), then
\begin{equation}\label{gen-eq:universal-matrix-loss}
 \int(\sqrt{a_n}-\sqrt{a_*})^2\,dm\longrightarrow\Gamma
\end{equation}
entrywise. In this last case, \(\Gamma=0\) is equivalent to strong
\(L^2\) convergence of the roots and to strong \(L^1\) convergence of
the covariance fields.
\end{theorem}

\begin{proof}
The map \(a\mapsto\tr\sqrt a\) is strictly concave on the positive
semidefinite cone. If two optimal measures had different densities on
an \(m\)-positive set, their midpoint would be feasible with strictly
larger reward. Thus all optimal densities agree; call the common field
\(a_*\).

For a stochastic optimizer all inequalities in
\eqref{gen-eq:stochastic-eulerian-chain} are equalities, by
Theorem~\ref{gen-thm:relaxation}. Write the density of its combined
flux as \(\bar\alpha+b\), where \(b\succeq0\) comes from the expected
singular continuous bracket and the jump chords. Strict monotonicity of
\(\tr\sqrt{\cdot}\) in a nonzero positive direction forces \(b=0\)
almost everywhere. Strictness of conditional concavity then forces
\(\alpha_t=\bar\alpha(t,M_t)\). The common optimal density is
\(a_*\), proving \eqref{gen-eq:optimal-ac-bracket} and the singularity
assertion. Equation~\eqref{gen-eq:matrix-mass} proves
\eqref{gen-eq:Gamma}. The time-dependent quadratic tests similarly give
\eqref{gen-eq:Gamma-time}. Integrating the chord variable in
\eqref{gen-eq:chord-measure} gives
\[
 \boldsymbol\Gamma(dt)
   =\E[dC_t^s]
       +\E\sum_{0<u\le T}
             \Delta M_u\Delta M_u^\top\,\delta_u(dt),
\]
because \(2\int_0^1(1-s)ds=1\). If \(v\in\ker\Gamma\), the two
nonnegative terms in
\(v^\top\Gamma v=\E[v^\top C_T^sv]+
\E\sum_u(v\cdot\Delta M_u)^2\) both vanish. A basis of the kernel
then gives the asserted subspace restriction and the It\^o projection.

If \(\Gamma=0\), the preceding nonnegative identity forces the singular continuous bracket and every jump of every optimizer to vanish. Thus every optimizer is an It\^o martingale. Positivity also makes \(S_*=0\). The feasible integrable
field \(a_*\) has an It\^o superposition by~\cite[Theorem~2.5]{Trevisan},
whose action is \(\Vfull(\mu)\). Conversely an optimal It\^o martingale has
no singular continuous bracket or jump measure; its conditional field
is \(a_*\), so \(K=\int a_*dm\) and \(\Gamma=0\).

We prove convergence of every maximizing sequence without assuming
uniform integrability of its covariances. Suppose convergence in
measure fails. There are \(\eta,\delta>0\) and a subsequence for which
\(m\{\|a_n-a_*\|_{\mathrm F}\ge\eta\}\ge\delta\). The common bound
\(\int\tr a_n\,dm\le E\) lets us choose \(R\) so that outside a set
of measure at most \(\delta/2\), both \(a_n\) and \(a_*\) have trace at
most \(R\). On the compact set of pairs of positive matrices with that
trace bound and distance at least \(\eta\), strict concavity has a
strictly positive minimum gap. The midpoint of \(A_n\) and a fixed
optimizer would then exceed the limiting optimal reward by a fixed
positive amount. This is impossible. Hence \(a_n\to a_*\) in measure.

The roots converge in measure and have bounded \(L^2(m)\) norms.
They consequently converge weakly in \(L^2\): convergence in measure
and uniform \(L^2\) boundedness give convergence against bounded tests
by uniform integrability in \(L^1\), and bounded tests are dense in
\(L^2\). Compactness of the covariance measures and upper
semicontinuity of the action make every measure cluster point optimal.

When \(S_n=0\), the matrix identity \(\int a_n\,dm=K\) is exact.
Expanding the matrix square gives
\[
 \int(\sqrt{a_n}-\sqrt{a_*})^2dm
 =K+\int a_*dm-
    \int\sqrt{a_n}\sqrt{a_*}\,dm-
    \int\sqrt{a_*}\sqrt{a_n}\,dm.
\]
Each mixed term converges to \(\int a_*dm\) by weak \(L^2\)
convergence. This proves \eqref{gen-eq:universal-matrix-loss}.
Taking traces proves the criterion for strong convergence of the roots.
Such convergence implies \(L^1\) covariance convergence by
Cauchy--Schwarz applied to the product difference. Conversely
\(L^1\) covariance convergence implies convergence of the total matrix
integrals, hence \(\Gamma=0\).
\end{proof}

The last statement applies whenever an exact-marginal It\^o maximizing
sequence reaches the relaxed value. It does not assert that every
It\^o-feasible curve has such a sequence. The regularizations in
Theorem~\ref{gen-thm:relaxation} approximate the prescribed curve as
well as its covariance measure.

\section{A covariance measure need not have a stochastic realization}
\label{gen-sec:nonrealization}

Equality of the two variational values does not identify their optimizer
sets. The following example gives the obstruction explicitly.

\begin{proposition}[The affine point-to-sphere curve]
\label{gen-prop:nonrealization}
Let \(d\ge2\), let \(\nu\) be uniform probability on the unit sphere,
and prescribe
\[
 \mu_t=(1-t)\delta_0+t\nu,\qquad 0\le t\le1.
\]
There is exactly one c\`adl\`ag martingale path law with these
marginals. It is
\(M_t=Y\mathbf1_{\{U\le t\}}\), where \(U\) is uniform on \([0,1]\)
and independent of \(Y\sim\nu\). Its combined covariance measure is
\(dt\,S_\nu\), where
\begin{equation}\label{gen-eq:spherical-chord}
 S_\nu(dx)=\frac{2(1-|x|)}{|\mathbb S^{d-1}|\,|x|^{d-1}}
             \frac{xx^\top}{|x|^2}\,
             \mathbf1_{\{0<|x|<1\}}\,dx.
\end{equation}
The positive matrix measure \(dt\,Q_G\), with
\begin{equation}\label{gen-eq:Green-flux}
 Q_G(dx)=G_d(|x|)I\,\mathbf1_{\{|x|<1\}}\,dx,
 \qquad
 G_d(r)=
 \begin{cases}
  \pi^{-1}\log(1/r),&d=2,\\
  \dfrac{2(r^{2-d}-1)}{(d-2)|\mathbb S^{d-1}|},&d\ge3,
 \end{cases}
\end{equation}
is also feasible and has the same trace mass. It is not the combined
flux of any martingale with the prescribed marginals. Both measures
are optimal for the relaxed problem, whose value is zero.
\end{proposition}

\begin{proof}
A c\`adl\`ag path with these marginals stays in
\(\{0\}\cup\mathbb S^{d-1}\): first impose this at all rational times,
then use right continuity. A martingale in the closed unit ball is
absorbed on the sphere because every sphere point is extreme. Thus
the path makes a single jump from zero to a point \(Y\) on the sphere,
at a time \(U\), and stays there. The identities
\[
 \mathbb P(U\le t,Y\in B)=t\nu(B)
\]
show that \(U\) is uniform and independent of \(Y\). Conversely this
process is a martingale in its natural filtration, because the unrevealed
mark has mean zero. Its continuous bracket is zero. Substituting the
jump into \eqref{gen-eq:chord-measure} gives
\[
 S_\nu=2\int_{\mathbb S^{d-1}}\int_0^1
                   (1-s)yy^\top\delta_{sy}\,ds\,\nu(dy).
\]
Polar coordinates give \eqref{gen-eq:spherical-chord}.

Let Brownian motion start at zero and stop when it first reaches the
unit sphere. Its exit law is \(\nu\), and its occupation measure has
the Green density \(G_d\) in \eqref{gen-eq:Green-flux}. Equivalently,
the displayed formula is the Dirichlet fundamental solution of
\(-\tfrac12\Delta\) in the ball with pole zero. Expected It\^o formula,
or direct integration by parts, gives
\[
 \tfrac12\operatorname{div}\operatorname{div}Q_G
   =\nu-\delta_0
   =\tfrac12\operatorname{div}\operatorname{div}S_\nu,
 \qquad \int\tr dQ_G=\int\tr dS_\nu=1.
\]
The Green matrix is full rank at each interior point other than zero.
The chord matrix has rank one there. They therefore differ for
\(d\ge2\), and uniqueness of the prescribed path law excludes
stochastic realization of \(dtQ_G\). Both measures are singular to
the occupation measure \(dt\,\mu_t(dx)\), so both have action zero.
The unique path law also has action zero.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex,font=\small,scale=1.1]
 \begin{scope}[shift={(-2.5,0)}]
  \draw[Ink,thick] (0,0) circle (1.35);
  \foreach \x/\y in {-.65/0,.65/0,0/-.65,0/.65,-.45/-.45,.45/.45,-.45/.45,.45/-.45}{
    \draw[Blue,<->] (\x-.14,\y)--(\x+.14,\y);
    \draw[Blue,<->] (\x,\y-.14)--(\x,\y+.14);
  }
  \fill[Ink] (0,0) circle (1.4pt);
  \node at (0,1.7) {\(Q_G(x)=G_d(|x|)I\)};
  \node[align=center] at (0,-1.75) {Brownian Green covariance\\full rank in the ball};
 \end{scope}
 \begin{scope}[shift={(2.5,0)}]
  \draw[Ink,thick] (0,0) circle (1.35);
  \foreach \ang in {0,45,...,315}{
    \draw[Teal,<->] (\ang:.51)--(\ang:.81);
  }
  \fill[Ink] (0,0) circle (1.4pt);
  \node at (0,1.7) {\(S_\nu(x)\in\R_+xx^\top\)};
  \node[align=center] at (0,-1.75) {expected jump-chord covariance\\rank one in the radial direction};
 \end{scope}
 \node at (0,-2.7)
   {\(\tfrac12\operatorname{div}\operatorname{div}Q_G
        =\nu-\delta_0
        =\tfrac12\operatorname{div}\operatorname{div}S_\nu\)};
\end{tikzpicture}
\caption{The same full-marginal Hessian equation admits the two covariance
fluxes shown here. The fixed point-to-sphere marginal curve permits a
unique one-jump path law, whose flux is the radial matrix on the right.
The glyphs show matrix directions rather than density magnitudes.}
\label{gen-fig:flux-realization}
\end{figure}

The scalar affine three-point obstruction already appears after
Corollary~5.3 of Huesmann--Trevisan~\cite{HT}. The proposition isolates
the additional multidimensional distinction between a covariance
measure and the jump chords of a process. Nonlocal superposition
theorems start with a specified jump kernel and its nonlocal generator
\cite[Theorem~1.5]{RXZ};
the Hessian equation by itself does not specify that information.

\section{Products, the Gaussian bound and its equality cases}
\label{gen-sec:products}

The common covariance in Theorem~\ref{gen-thm:defect} behaves exactly
under products. The corresponding value also has a sharp bound depending
only on the prescribed covariance curve.

\begin{theorem}[Tensorization]\label{gen-thm:tensorization}
Let \(\mu^1\) and \(\mu^2\) be two curves satisfying the standing
assumptions, in dimensions \(d_1\) and \(d_2\), on the same interval.
For \(\mu_t=\mu_t^1\otimes\mu_t^2\),
\[
 \Vfull(\mu)=\Vfull(\mu^1)+\Vfull(\mu^2).
\]
Independent optimal martingales give an optimizer. The unique diffuse
covariance and the total singular defect are
\[
 a_*(t,x_1,x_2)=
 \begin{pmatrix}a_*^1(t,x_1)&0\\0&a_*^2(t,x_2)\end{pmatrix},
 \qquad
 \Gamma_\mu=\begin{pmatrix}\Gamma_{\mu^1}&0\\0&\Gamma_{\mu^2}\end{pmatrix}.
\]
Every optimal martingale has zero cross-covariance between its two
continuous martingale parts with absolutely continuous bracket. An It\^o optimizer
exists exactly when each factor has an It\^o optimizer.
\end{theorem}
\begin{proof}
For a positive block matrix \(A\), trace concavity applied to its
average with its conjugate by \(\operatorname{diag}(I,-I)\) gives
\[
 \tr\sqrt A\le\tr\sqrt{A_{11}}+\tr\sqrt{A_{22}}.
\]
Strict concavity gives equality only when \(A_{12}=0\).
For any joint martingale, the two diagonal blocks of its absolutely
continuous bracket are the corresponding brackets of its coordinate
martingales. Integration proves the value upper bound. Independent
optimal factor laws attain the sum and have the asserted block
covariance. The uniqueness assertion of Theorem~\ref{gen-thm:defect}
identifies this field for every optimizer. Product marginal laws have
block diagonal covariance increments, so subtraction gives the formula
for \(\Gamma_\mu\). The final assertion follows from the exact
It\^o criterion.
\end{proof}

Let \(\bar x\) be the common mean and put
\[
 C(t)=\int(x-\bar x)(x-\bar x)^{\mathsf T}\mu_t(dx).
\]
This is a continuous matrix-valued increasing function. Denote the
Lebesgue density of its matrix Stieltjes measure by \(\dot C_{\ac}(t)\).

\begin{theorem}[The sharp covariance bound and Gaussian rigidity]
\label{gen-thm:gaussian-rigidity}
For every curve under the standing assumptions,
\begin{equation}\label{gen-eq:gaussian-bound}
 \Vfull(\mu)\le\int_0^T\tr\sqrt{\dot C_{\ac}(t)}\,dt.
\end{equation}
If \(C\) is absolutely continuous, equality holds if and only if
\begin{equation}\label{gen-eq:gaussian-convolution}
 \mu_t=\mu_0*N(0,C(t)-C(0))\qquad(0\le t\le T).
\end{equation}
In that case the unique optimal path law is
\[
 M_t=M_0+\int_0^t\sqrt{\dot C(s)}\,dW_s,
 \qquad M_0\sim\mu_0,
\]
with \(M_0\) independent of \(W\). The matrices \(\dot C(t)\) may
be singular, and no density assumption is imposed on \(\mu_0\).
\end{theorem}
\begin{proof}
For any competitor, the expected total quadratic variation on an
interval is the corresponding increment of \(C\). Consequently
\(\E\alpha_t\preceq\dot C_{\ac}(t)\) almost everywhere.
Concavity and monotonicity give
\[
 \E\tr\sqrt{\alpha_t}
 \le\tr\sqrt{\E\alpha_t}
 \le\tr\sqrt{\dot C_{\ac}(t)}.
\]
This proves the bound. If the values agree, an optimizer exists by
Theorem~\ref{gen-thm:attainment}, and both inequalities are equalities
almost everywhere. Strict concavity and strict monotonicity imply
\(\alpha_t=\dot C_{\ac}(t)\) almost surely for almost every \(t\).
When \(C\) is absolutely continuous, this bracket already uses the
entire expected quadratic variation. Positivity forces both the
singular continuous bracket and the sum of squared jumps to vanish.
The Brownian representation in Lemma~\ref{gen-lem:polar} now gives
the displayed deterministic-coefficient stochastic integral. It has
the convolution marginals \eqref{gen-eq:gaussian-convolution}, and its
law is uniquely determined. Conversely that stochastic integral is
feasible whenever \eqref{gen-eq:gaussian-convolution} holds, and it
attains the bound.
\end{proof}

\subsection{Exact deficits and covariance tails}\label{sec:envelope}

Assume now that \(C\) is absolutely continuous, and write
\[
 Q(t)=\dot C(t)\succeq0,\qquad
 G(t)=\int_0^tQ(s)\,ds.
\]
Define the comparison curve and its action by
\begin{equation}\label{eq:hatmu}
 \widehat\mu_t=\mu_0*N(0,G(t)),\qquad
 \mathcal U=\int_0^T\tr\sqrt{Q(t)}\,dt.
\end{equation}
For any competing c\`adl\`ag martingale \(M\), set
\(\Delta(M)=\mathcal U-\cJ(M)\). Decompose its full quadratic variation as
\[
 d[M]_t=\alpha_t\,dt+d\mathsf S_t,
 \qquad
 d\mathsf S_t=d\langle M^c\rangle_t^{\,s}
                  +\sum_{0<u\le T}\Delta M_u\Delta M_u^{\mathsf T}\delta_u(dt).
\]
The positive matrix measure \(\mathsf S\) contains the singular continuous
bracket and the squared jumps. Its expectation need not be singular in
physical time. The expected measure identity is
\begin{equation}\label{eq:expectedalpha}
 \E[\alpha_t\,dt+d\mathsf S_t]=Q(t)\,dt.
\end{equation}
Let \(Q^\dagger\) denote the Moore--Penrose pseudoinverse.

\begin{theorem}[Exact covariance deficit]\label{thm:envelope}
Every competing c\`adl\`ag martingale satisfies
\begin{equation}\label{eq:covidentity}
\begin{split}
 \Delta(M)
 ={}&\frac12\E\int_0^T
   \big\|(Q(t)^\dagger)^{1/4}\sqrt{\alpha_t}-Q(t)^{1/4}\big\|_F^2\,dt\\
 &+\frac12\E\int_0^T (Q(t)^\dagger)^{1/2}:d\mathsf S_t.
\end{split}
\end{equation}
Both terms are finite and nonnegative. In the It\^o class the second term
vanishes, so the first term alone is the exact deficit. Equality holds
precisely when \(\mathsf S=0\) and \(\alpha_t=Q(t)\) almost everywhere.
The unique equality law is
\begin{equation}\label{eq:gaussianincrement}
 Y_t=Y_0+\int_0^tQ(s)^{1/2}\,dW_s,\qquad
 Y_0\sim\mu_0,
\end{equation}
with \(Y_0\) independent of \(W\). Singular matrices and noncommuting
matrices at different times are allowed.
\end{theorem}

\begin{proof}
Let \(P(t)\) be the orthogonal projection onto \(\ker Q(t)\).
Pairing \eqref{eq:expectedalpha} with \(P(t)\) gives
\[
 \E\int_0^T\tr(P(t)\alpha_t)\,dt
       +\E\int_0^T P(t):d\mathsf S_t=0.
\]
Positivity therefore forces \(\alpha_t\) and \(\sqrt{\alpha_t}\) to
annihilate \(\ker Q(t)\) almost everywhere. The same statement for the
matrix density of \(d\mathsf S\), with respect to its trace, holds
almost surely for \(\tr d\mathsf S\)-almost every time.

Put \(H(t)=(Q(t)^\dagger)^{1/2}\). The expected measure identity, first
paired with bounded spectral truncations of \(H\) and then by monotone
convergence, gives
\[
 \E\int_0^T H(t):\alpha_t\,dt
       +\E\int_0^T H(t):d\mathsf S_t
 =\int_0^T\tr\sqrt{Q(t)}\,dt.
\]
The right side is finite by Cauchy--Schwarz. On \(\operatorname{Ran}Q(t)\),
expanding the squared norm in \eqref{eq:covidentity} gives
\[
 H(t):\alpha_t+\tr\sqrt{Q(t)}-2\tr\sqrt{\alpha_t}.
\]
Integration proves the identity, including finiteness of its terms.

If the deficit vanishes, the squared residual gives \(\alpha_t=Q(t)\).
The expected measure identity and positivity then give \(\mathsf S=0\)
almost surely. Conversely these conditions make the deficit zero.
For completeness, a continuous martingale with this deterministic
quadratic variation has, for every deterministic vector \(u\),
\[
 \E[e^{iu\cdot(M_t-M_s)}\mid\mathcal F_s]
 =\exp\!\left(-\frac12u^{\mathsf T}(G(t)-G(s))u\right).
\]
This follows from the complex exponential martingale, whose modulus is
bounded by a deterministic constant on a finite interval. Iteration
identifies independent Gaussian increments and independence from
\(\mathcal F_0\), hence exactly the law \eqref{eq:gaussianincrement}.
\end{proof}

\begin{theorem}[Comparison with the convolution curve under integrable covariance]
\label{thm:covpath}
For \(R>0\), define
\begin{equation}\label{eq:tailq}
 \tau_Q(R)=\int_{\{t:\lm(Q(t))>R\}}\tr Q(t)\,dt.
\end{equation}
Every competing c\`adl\`ag martingale \(M\) can be coupled to \(Y\) in
\eqref{eq:gaussianincrement}, with \(Y_0=M_0\), so that
\begin{align}
 \sup_{0\le t\le T}\E|M_t-Y_t|^2
 &\le2\sqrt R\,\Delta(M)+2\tau_Q(R),\label{eq:covmargbound}\\
 \E\sup_{0\le t\le T}|M_t-Y_t|^2
 &\le8\sqrt R\,\Delta(M)+8\tau_Q(R).\label{eq:covpathbound}
\end{align}
In particular, if \(Q(t)\preceq\Lambda I\) almost everywhere and
\(\Lambda>0\), then
\begin{equation}\label{eq:uniformgap}
 \Delta(M)\ge\frac1{2\sqrt\Lambda}
       \sup_{0\le t\le T}W_2^2(\mu_t,\widehat\mu_t).
\end{equation}
\end{theorem}

\begin{proof}
Use Lemma~\ref{gen-lem:polar} to write, on an enlarged filtration,
\[
 M_t=M_0+\int_0^t\sqrt{\alpha_s}\,dW_s+L_t,
 \qquad [L,W]=0,\qquad d[L]=d\mathsf S.
\]
Set \(Y_0=M_0\) and \(dY_t=\sqrt{Q(t)}\,dW_t\).
The Brownian motion is independent of the initial sigma-algebra, so
\(Y\) has the law \eqref{eq:gaussianincrement}. Martingale isometry gives
\[
 \E|M_T-Y_T|^2
 =\E\int_0^T\|\sqrt{\alpha_t}-\sqrt{Q(t)}\|_F^2\,dt
                    +\E\tr\mathsf S_T.
\]
On the deterministic set of times where \(\lm(Q)\le R\), the range
property proved above gives
\[
 \sqrt\alpha-\sqrt Q
 =Q^{1/4}\big((Q^\dagger)^{1/4}\sqrt\alpha-Q^{1/4}\big).
\]
The squared norm is at most \(\sqrt R\) times the residual squared norm.
On the same set, \(H\succeq R^{-1/2}I\) on \(\operatorname{Ran}Q\),
which carries \(d\mathsf S\). Consequently the contribution of this
set to the preceding isometry is at most \(2\sqrt R\,\Delta(M)\).

On the complementary time set \(B_R\), positivity gives
\(\tr(\sqrt\alpha\sqrt Q)\ge0\). Therefore
\eqref{eq:expectedalpha} yields
\begin{align*}
 &\E\int_{B_R}\|\sqrt\alpha-\sqrt Q\|_F^2\,dt
                       +\E\int_{B_R}\tr d\mathsf S\\
 &\quad\le\E\int_{B_R}\tr\alpha\,dt
          +\int_{B_R}\tr Q\,dt+\E\int_{B_R}\tr d\mathsf S\\
 &\quad=2\int_{B_R}\tr Q\,dt=2\tau_Q(R).
\end{align*}
Isometry at each time proves \eqref{eq:covmargbound}, since the
right side bounds the terminal bracket of \(M-Y\). Doob's inequality
gives \eqref{eq:covpathbound}. Under the uniform cap, take \(R=\Lambda\);
the tail vanishes, and the marginal coupling proves
\eqref{eq:uniformgap}.
\end{proof}

\begin{corollary}[Stability toward the Gaussian convolution curve]
\label{gen-cor:gaussian-stability}
If \(C\) is absolutely continuous and \(0\preceq\dot C(t)\preceq LI\),
with \(L>0\), then every competing c\`adl\`ag martingale can be coupled
to the Gaussian-convolution martingale \(Y\) so that
\begin{equation}\label{gen-eq:gaussian-path-stability}
 \E\sup_{0\le t\le T}|M_t-Y_t|^2\le8\sqrt L\,\Delta(M).
\end{equation}
Moreover,
\[
 \sup_t W_2^2(\mu_t,\widehat\mu_t)
 \le2\sqrt L\left\{\int_0^T\tr\sqrt{\dot C(t)}\,dt-\Vfull(\mu)\right\}.
\]
\end{corollary}
\begin{proof}
Take \(R=L\) in Theorem~\ref{thm:covpath}, and apply its marginal
bound to an optimizer supplied by Theorem~\ref{gen-thm:attainment}.
\end{proof}

\begin{corollary}[A strict quantitative gap for the supremum]\label{cor:strict}
If \(\mu_t\ne\widehat\mu_t\) at any time, then
\begin{equation}\label{eq:strictsup}
 \Vfull(\mu)<\mathcal U.
\end{equation}
More explicitly, let
\(\delta=\sup_tW_2^2(\mu_t,\widehat\mu_t)>0\).
Whenever \(2\tau_Q(R)\le\delta/2\), every competing c\`adl\`ag
martingale has
\begin{equation}\label{eq:tailgap}
 \Delta(M)\ge\frac{\delta}{4\sqrt R}.
\end{equation}
The same bounds hold for the It\^o supremum when that class is
nonempty, irrespective of its attainment.
\end{corollary}
\begin{proof}
Both curves are \(W_2\)-continuous on a compact time interval, so
\(\delta\) is finite. It is positive if a marginal differs.
Integrability of \(\tr Q\) gives \(\tau_Q(R)\to0\).
The left side of \eqref{eq:covmargbound} is at least \(\delta\), and
the stated choice of \(R\) gives \eqref{eq:tailgap}.
\end{proof}
\begin{example}[A feasible curve separated from the envelope]\label{ex:mixture}
Let $T=1$ and
\begin{equation}\label{eq:mixture}
 \mu_t=\frac12N(0,t/4)+\frac12N(0,7t/4).
\end{equation}
This is the marginal curve of $X_t=VW_t$, where $V$, independent of $W$, equals $1/2$ or $\sqrt7/2$ with equal probabilities and is included in the initial sigma-algebra. Its covariance derivative is $Q(t)=1$, so the covariance envelope is $\mathcal U=1$ and the comparison curve is $\widehat\mu_t=N(0,t)$.

The mixture has fourth moment $75t^2/16$, whereas $N(0,t)$ has fourth moment $3t^2$. Thus the curves differ for every $t>0$. Corollary~\ref{cor:strict} gives a strictly positive gap from $1$ for the supremum over \emph{all} It\^o realizations of \eqref{eq:mixture}, including those with path-dependent volatility. The same strict gap holds in the full c\`adl\`ag class.

Writing $g_v$ for the centered Gaussian density of variance $v$, the unique scalar covariance field is
\begin{equation}\label{eq:mixturecov}
 a(t,x)=\frac{\tfrac14g_{t/4}(x)+\tfrac74g_{7t/4}(x)}
                   {g_{t/4}(x)+g_{7t/4}(x)}\in[1/4,7/4]
 \qquad(t>0).
\end{equation}
Conditional covariance gives \eqref{eq:mixturecov}; Theorem~\ref{thm:scalar} gives uniqueness. The covariance selector is therefore explicit, and Theorem~\ref{thm:scalar} attains its It\^o action through superposition.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=4.8cm,>=Latex,font=\small]
 \draw[->,Ink] (-3.5,0)--(3.6,0) node[right] {$x$};
 \draw[->,Ink] (-3.3,0)--(-3.3,.65) node[above] {density};
 \foreach \x in {-3,-2,-1,0,1,2,3}{
   \draw (\x,0)--(\x,-.009) node[below] {$\x$};}
 \foreach \y in {.2,.4,.6}{
   \draw (-3.3,\y)--(-3.36,\y) node[left] {$\y$};}
 \draw[Blue,very thick,domain=-3.2:3.2,samples=120]
   plot (\x,{exp(-\x*\x/2)/sqrt(2*pi)});
 \draw[Teal,very thick,domain=-3.2:3.2,samples=160]
   plot (\x,{.5*exp(-\x*\x/(.5))/sqrt(.5*pi)+.5*exp(-\x*\x/(3.5))/sqrt(3.5*pi)});
 \draw[Blue,very thick] (1.15,.61)--(1.65,.61);
 \node[anchor=west] at (1.7,.61) {$N(0,1)$};
 \draw[Teal,very thick] (1.15,.55)--(1.65,.55);
 \node[anchor=west] at (1.7,.55) {$\mu_1$};
\end{tikzpicture}
\caption{Exact time-one densities for the mixture curve \eqref{eq:mixture} and its Gaussian convolution comparison. Both have variance one, while their different densities force a strict loss from the covariance envelope for every realization of the mixture curve, by Corollary~\ref{cor:strict}.}
\label{fig:mixture}
\end{figure}

\FloatBarrier
\Needspace{8\baselineskip}
\begin{corollary}[Arbitrary Gaussian covariance paths]\label{cor:gaussiancurve}
If $\mu_t=N(b,S(t))$ and $S$ is absolutely continuous with $S'\succeq0$, the unique full-marginal Bass optimizer is the independent-increment Gaussian martingale with covariance derivative $S'$. More generally, for every $\mu_0\in\cP_2$ and every such covariance increment path, \eqref{eq:gaussianincrement} is the unique optimizer for the convolution curve \eqref{eq:hatmu}.
\end{corollary}
\begin{proof}
The prescribed curve equals its convolution comparison curve. Apply the equality classification in Theorem~\ref{thm:envelope}.
\end{proof}

The two-endpoint covariance identity in~\cite{Covariance} already gives an exact deficit and convolution equality criterion for arbitrary reference laws. The results here retain its quadratic mechanism while fixing every intermediate marginal. Formula~\eqref{eq:covidentity} supplies a local-in-time residual, and \eqref{eq:covpathbound} prevents a sequence of nearly extremal paths from approaching the covariance bound unless the entire prescribed curve has the required convolution form.

\begin{example}[A singular defect with continuous optimal paths]
\label{gen-ex:singular-clock}
Let \(s:[0,1]\to[0,1]\) be the Cantor function and prescribe
\(\mu_t=N(0,s(t))\). The Gaussian martingale \(M_t=B_{s(t)}\)
is continuous and has a singular continuous bracket. Since
\(\dot C_{\ac}=0\), Theorem~\ref{gen-thm:gaussian-rigidity} gives
\(\Vfull(\mu)=0\), \(a_*=0\), and \(\Gamma=1\).
Thus the matrix \(\Gamma\) characterizes It\^o attainment. Whether
jumps are necessary additionally depends on the spatial marginal
geometry, as Theorem~\ref{thm:jump} shows.
\end{example}

\section{A polar flat segment and its occupation covariance}\label{sec:setup}

From this section through Section~\ref{sec:budget}, the time interval is \([0,1]\). We construct a curve for which the It\^o value \(\Vito(\mu)\) and the c\`adl\`ag value \(\Vfull(\mu)\) agree, while every optimizer must jump.

For a narrowly continuous curve \(\mu_t\), set \(m(dt,dw)=dt\,\mu_t(dw)\). For \(\psi\in C^\infty([0,1]\times\R^d)\) compactly supported in space, write
\[
 L_\mu(\psi)=\mu_1(\psi(1,\cdot))-\mu_0(\psi(0,\cdot))
             -\int\partial_t\psi\,dm.
\]
A feasible covariance field is a Borel function \(a:[0,1]\times\R^d\to\PSD\) such that
\begin{equation}\label{eq:FP}
 \int\tr a\,dm<\infty,\qquad
 \int D_w^2\psi:a\,dm=2L_\mu(\psi)\quad\hbox{for every }\psi.
\end{equation}
We use \(B:C=\tr(B^\top C)\) and
\[
 J(a)=\int\tr\sqrt a\,dm.
\]
The square root is always the positive semidefinite square root. All matrix integrals below are entrywise.

\begin{proposition}[Reduction to covariance fields]\label{prop:reduction}
For an It\^o-feasible \(\cP_2\) curve with finite total covariance energy,
\[
 \Vito(\mu)=\sup\{J(a):a\text{ satisfies }\eqref{eq:FP}\}.
\]
Every feasible field has a square-integrable It\^o realization. If a path-dependent realization attains \(\Vito(\mu)\), a covariance field also attains it.
\end{proposition}

\begin{proof}
For a realization with bracket density \(\alpha_t\), take a jointly measurable version of
\[
 a(t,w)=\E[\alpha_t\mid M_t=w].
\]
It\^o's formula gives \eqref{eq:FP}. The map \(A\mapsto\tr\sqrt A\) is concave on \(\PSD\), so conditional Jensen gives
\[
 \cJ(M)\le \int\tr\sqrt a\,dm.
\]
Conversely, diffusion superposition~\cite[Theorem~2.5]{Trevisan} applied to \eqref{eq:FP} gives a continuous martingale solving the corresponding martingale problem, with bracket \(a(t,M_t)\,dt\). The integrated trace and the initial second moment give square integrability. Its action is \(J(a)\). These two constructions prove every assertion.
\end{proof}

\begin{theorem}[Scalar covariance uniqueness and attainment]\label{thm:scalar}
Let \((\mu_t)_{0\le t\le1}\subset\cP_2(\R)\) admit a square-integrable It\^o martingale realization. Then \eqref{eq:FP} has a unique nonnegative integrable solution up to \(m\)-null sets. The global relaxed covariance measure is also unique and equals this field times \(m\). In particular \(\Vito(\mu)=\Vfull(\mu)\), the common defect is zero, and every unrestricted optimizer is an It\^o martingale.
\end{theorem}

\begin{proof}
Let \(a,b\) be two solutions. Testing the difference with \(\eta(t)f(w)\) shows that, for almost every \(t\),
\[
 \partial_{ww}\big((a(t,\cdot)-b(t,\cdot))\mu_t\big)=0
\]
in distributions. Use a countable dense collection of smooth compactly supported spatial tests to choose a common exceptional set of times. The signed measure in parentheses is finite for almost every \(t\). A distribution on \(\R\) with zero second derivative is affine. The only affine distribution which is a finite signed measure on all of \(\R\) is zero. Thus \(a=b\), \(m\)-almost everywhere. Proposition~\ref{prop:reduction} supplies a realization of this field and proves its It\^o optimality.

For the global claim, the known It\^o realization makes the second-moment
function \(e(t)\) absolutely continuous. Lemma~\ref{gen-lem:flux-compactness}
therefore makes the time marginal of every finite relaxed covariance
measure \(A\) equal to \(e'(t)\,dt\), so \(A\) disintegrates as \(dt\,A_t\)
with finite positive spatial measures. Comparing with the known diffuse
It\^o flux gives
\(\partial_{ww}(A_t-a(t,\cdot)\mu_t)=0\) for almost every \(t\).
The same finite-measure argument forces \(A_t=a(t,\cdot)\mu_t\).
Thus the entire relaxed covariance is unique and diffuse.
Theorem~\ref{gen-thm:defect} gives \(\Gamma=0\) and makes every
unrestricted optimizer It\^o.
\end{proof}

We will use two elementary properties of continuous martingales. Their bracket measure gives no mass to a fixed spatial point: for \(c\in\R^d\), the scalar occupation formula gives
\begin{equation}\label{eq:no-point-bracket}
 \int_0^1\one_{\{M_t=c\}}\,d\tr\langle M\rangle_t
 \le\sum_{i=1}^d\int_0^1\one_{\{M_t^i=c_i\}}\,d\langle M^i\rangle_t=0.
\end{equation}
Also, a martingale supported in a strictly convex closed ball is absorbed when it reaches the sphere. The conditional expectation of a probability supported in that ball can equal an extreme boundary point only when the conditional law is a point mass. The stopping-time version follows from the martingale property. Both facts apply without a Markov assumption.

\subsection{A convex potential with a polar flat segment}\label{sec:potential}

Fix \(d\ge2\), write \(w=(x,y)\in\R\times\R^{d-1}\), and set
\[
 \Omega=B(0,2),\qquad z=(0,1,0,\ldots,0),\qquad
 F=[-1,1]\times\{0\}.
\]
Let
\[
 f(x)=(3-x)^{-1/2},\qquad \delta=\frac1{10000d},\qquad
 \chi(s)=
 \begin{cases}e^{-1/s},&s>0,\\0,&s\le0.\end{cases}
\]
Define the smooth convex function \(g\) by
\begin{equation}\label{eq:g}
 g''(x)=G(x)=\delta\chi(|x|-1),\qquad g=g'=0\ \text{on }[-1,1].
\end{equation}
Outside this interval,
\[
 h(x):=g'(x)=\operatorname{sgn}(x)\delta
                 \int_0^{|x|-1}\chi(s)\,ds.
\]
One further integration fixes \(g\). Our potential and Hessian are
\begin{equation}\label{eq:potential}
 \phi(x,y)=f(x)|y|^2+g(x),\qquad H=D^2\phi.
\end{equation}
They are smooth on a neighborhood of \(\overline\Omega\).

\begin{lemma}[Hessian and directional sign]\label{lem:sign}
The potential \(\phi\) is convex near \(\overline\Omega\). Its Hessian is positive definite on \(\overline\Omega\setminus F\), while
\[
 \ker H(w)=\R e_1\quad(w\in F),\qquad
 \{\nabla\phi=0\}=F.
\]
Writing \(T=\tr H^{-1}\) off \(F\), one has
\begin{equation}\label{eq:sign}
 \nabla\phi\cdot\nabla T\le0
 \quad\text{on }\overline\Omega\setminus F.
\end{equation}
\end{lemma}

\begin{proof}
Put \(r=|y|\), \(u=3-x\in[1,5]\), and
\[
 D=ff''-2(f')^2=\tfrac14u^{-3},\qquad E=fG+r^2D.
\]
In the axial and radial-normal directions the Hessian block is
\[
 \begin{pmatrix}
  G+r^2f''&2rf'\\
  2rf'&2f
 \end{pmatrix}.
\]
Its determinant is \(2E\), and the remaining \(d-2\) eigenvalues are \(2f\). This proves the definiteness and kernel assertions, including at \(r=0\) by continuity. The formula \(\nabla\phi=(h+f'r^2,2fy)\) proves the assertion about its zero set. The inverse trace is
\begin{equation}\label{eq:inverse-trace}
 T=T_2+\frac{d-2}{2f},\qquad
 T_2=\frac{f+G/2+r^2f''/2}{E}.
\end{equation}

We give the sign calculation explicitly because it is responsible for polarity of the complete segment, including its endpoints. Direct differentiation yields
\begin{equation}\label{eq:sign-expansion}
\begin{split}
 E^2\nabla\phi\cdot\nabla T_2
  &=(h+f'r^2)(B_0+r^2B_2+r^4B_4)
       +4fr^2((f')^2G-Df),\\
 B_0&=-f^2G'-\tfrac12f'G^2,\\
 B_2&=-\tfrac58u^{-9/2}-(f')^2G'+f'f''G,\\
 B_4&=-\tfrac3{64}u^{-13/2}.
\end{split}
\end{equation}
The derivatives used here are
\[
 f'=\tfrac12u^{-3/2},\quad
 f''=\tfrac34u^{-5/2},\quad
 f'''=\tfrac{15}8u^{-7/2},\quad
 D'=\tfrac34u^{-4}.
\]
For \(0<s\le1\), \(\chi\le1\), \(\chi'=\chi/s^2\le4/e^2<1\), and \(\chi^2\le\chi'\). Consequently
\begin{equation}\label{eq:g-bounds}
 |h|,G,|G'|\le\delta,\qquad G^2\le\delta|G'|.
\end{equation}
If \(A=\tfrac58u^{-9/2}\), then \(A\ge1/5000\), and
\[
 |-(f')^2G'+f'f''G|\le\tfrac58\delta.
\]
Thus \(B_2<0\) and \(B_4<0\) throughout the ball.

When \(x>1\), both \(h\) and \(G'\) are positive, so \(B_0<0\). Every product term in \eqref{eq:sign-expansion} is nonpositive. The possible positive term outside the product is at most \(\delta r^2\), whereas
\begin{equation}\label{eq:negative-base}
 -4f^2Dr^2=-u^{-4}r^2\le-r^2/625.
\end{equation}
The transverse contribution
\begin{equation}\label{eq:transverse}
 \nabla\phi\cdot\nabla\frac{d-2}{2f}
   =-\frac{(d-2)f'(h+f'r^2)}{2f^2}
\end{equation}
is also nonpositive. The same sign holds on \(-1\le x\le1\), where \(h=G=G'=0\).

When \(x<-1\), \(h,G'<0\), and
\[
 B_0\ge(1/5-\delta/4)|G'|>0.
\]
In the two-dimensional block, the possible positive terms in addition to \(hB_0\) satisfy
\[
\begin{array}{ll}
 f'r^2B_0\le \frac12\delta r^2,&
 hr^2B_2\le\frac58\delta r^2,\\[2pt]
 hr^4B_4\le\frac3{16}\delta r^2,&
 4fr^2(f')^2G\le\delta r^2.
\end{array}
\]
For the second bound, on this side \(B_2=-A+\text{a nonnegative term}\). The third uses \(r^4\le4r^2\). Their sum is at most \(37\delta r^2/16\).

Multiplying the positive part of \eqref{eq:transverse} by \(E^2\) and using
\(E^2\le2f^2G^2+2r^4D^2\) bounds it by
\[
 (d-2)|h|f'G^2+(d-2)|h|f'D^2r^4/f^2.
\]
The first term combines with \(hB_0\) to give
\[
 -|h|\bigl[f^2|G'|-(d-\tfrac32)f'G^2\bigr]\le0,
\]
because \(f^2\ge1/5\), \(f'\le1/2\), and \eqref{eq:g-bounds} holds. The remaining term is at most
\(\frac58(d-2)\delta r^2\). Combining this with \eqref{eq:negative-base} proves
\[
 E^2\nabla\phi\cdot\nabla T
 \le r^2\left[-\frac1{625}
       +\delta\left(\frac{37}{16}+\frac{5(d-2)}8\right)\right]<0
\]
when \(r>0\) on the left. At \(r=0\), \(x<-1\), the combined constant term is strictly negative. At \(r=0\), \(x>1\), \(hB_0<0\) and \eqref{eq:transverse} is nonpositive. This proves \eqref{eq:sign}.
\end{proof}

\begin{lemma}[Finite exit and segment polarity]\label{lem:exit}
The local strong solution
\begin{equation}\label{eq:seed-sde}
 dX_s=H(X_s)^{-1}\,dW_s,\qquad X_0=z,
\end{equation}
reaches \(\partial\Omega\) in a finite stopping time \(\tau\) before it can reach \(F\). The stopped process is a bounded martingale, and
\begin{equation}\label{eq:seed-energy}
 \E\tau<\infty,\qquad
 \E\int_0^\tau\tr H(X_s)^{-2}\,ds=3.
\end{equation}
The same polarity assertion holds for the local equation off \(F\) when its coefficient is multiplied by \(\one_{\{X_s\ne z\}}\).
\end{lemma}

\begin{proof}
The coefficient in \eqref{eq:seed-sde} is smooth and locally Lipschitz off \(F\). Let \(K\) bound \(\|H\|\) on \(\overline\Omega\). Stop the solution on a compact exhaustion of \(\Omega\setminus F\) and at deterministic times. Since \(H^{-1}\succeq K^{-1}I\), It\^o's formula gives
\[
 \E[\text{stopping time}]\le\frac{(4-|z|^2)K^2}{d}
                         =\frac{3K^2}{d}.
\]
The same calculation bounds the expected bracket by \(3\). Thus the bounded stopped martingale has a continuous limiting endpoint at its lifetime; if that endpoint lies off \(F\cup\partial\Omega\), local existence extends the solution.

For polarity, put \(U_s=\nabla\phi(X_s)\). Differentiating the inverse trace gives
\[
 \partial_iT
 =-\tr\bigl(H^{-1}(\partial_iH)H^{-1}\bigr)
 =-D^3\phi_i:H^{-2}.
\]
It\^o's formula therefore yields the exact identity
\begin{equation}\label{eq:gradient-sde}
 dU_s=dW_s-\tfrac12\nabla T(X_s)\,ds.
\end{equation}
Choose \(C\) so that \(C-\log|\nabla\phi|\) is positive on
\(\overline\Omega\setminus F\). The drift of this function along the stopped solution is
\begin{equation}\label{eq:log-generator}
 \frac{2-d}{2|U_s|^2}
 +\frac{U_s\cdot\nabla T(X_s)}{2|U_s|^2}\le0.
\end{equation}
At a first hit of \(|U|=\eta\), its value is at least \(C-\log\eta\). Optional stopping of the positive local supermartingale bounds the probability of such a hit before the outer sphere by a constant divided by \(C-\log\eta\). Letting \(\eta\downarrow0\) proves that \(F\), its endpoints included, cannot be reached.

The mean-time bound now implies finite exit through the outer sphere. Boundedness gives uniform integrability, and the stopped \(L^2\) identity gives
\[
 \E\tr\langle X\rangle_\tau
 =\E|X_\tau|^2-|z|^2=4-1=3.
\]
For the equation with holding at \(z\), the generator in \eqref{eq:log-generator} is multiplied by \(\one_{\{X_s\ne z\}}\); its sign is unchanged. The optional-stopping polarity proof therefore still applies.
\end{proof}

\subsection{Occupation density and an exactly complementary flux}\label{sec:occupation}

Let \(\nu_0=\law(X_\tau)\). Define the raw occupation and covariance measures by
\begin{equation}\label{eq:occupation}
 \rho(w)\,dw=\E\int_0^\tau\delta_{X_s}(dw)\,ds,
 \qquad Q_0(dw)=\rho(w)H(w)^{-2}\,dw.
\end{equation}
We justify the density notation and the support facts needed for recovery.

\begin{lemma}[Occupation and exit laws]\label{lem:occupation}
The density \(\rho\) is positive Lebesgue-almost everywhere in \(\Omega\), is smooth away from \(z\) and \(F\), and satisfies
\begin{equation}\label{eq:occupation-masses}
 \int_\Omega\rho\,dw=\E\tau,\qquad
 \int_\Omega\tr Q_0=3.
\end{equation}
The exit law has full support on \(\partial\Omega\) and mean \(z\). In distributions on a neighborhood of \(\overline\Omega\),
\begin{equation}\label{eq:Q0-source}
 \tfrac12\divv\divv Q_0=\nu_0-\delta_z.
\end{equation}
Moreover
\begin{equation}\label{eq:Cphi}
 C_\phi:=\int_\Omega\rho\,\tr H^{-1}\,dw
       =2[\nu_0(\phi)-\phi(z)]
       \in(0,\infty).
\end{equation}
\end{lemma}

\begin{proof}
The domain \(\Omega\setminus F\) is connected in every \(d\ge2\). Exhaust it by nested smooth connected relatively compact domains containing \(z\). On each domain the stopped coefficients are smooth and uniformly elliptic. The killed diffusion has an absolutely continuous transition kernel, and its Green density is strictly positive away from the starting point. These local facts follow from the positive heat kernel and the strong maximum principle for smooth uniformly elliptic operators; see, for example, the local diffusion theory in~\cite{SV}. The exit times of the exhaustion increase to \(\tau\), by continuity and Lemma~\ref{lem:exit}. The corresponding occupation measures therefore increase to the original occupation measure. This proves absolute continuity, and domination of every killed Green measure proves positivity almost everywhere. Local elliptic regularity for the adjoint Green equation gives smoothness away from \(z\) and \(F\).

For every open spherical cap, join \(z\) to that cap by a tube whose closure avoids \(F\). Smooth local ellipticity gives positive probability of following the tube and exiting through the cap. The local support theorem, applied after extending coefficients from the tube, therefore gives \(\supp\nu_0=\partial\Omega\). This argument uses ellipticity only on compact sets away from \(F\).

The occupation masses follow from \eqref{eq:seed-energy}. The stopped martingale property gives the mean of \(\nu_0\), and Dynkin's formula gives \eqref{eq:Q0-source}. Apply it to a smooth compactly supported extension of \(\phi\) agreeing with \eqref{eq:potential} near the ball. Since \(H:H^{-2}=\tr H^{-1}\), this gives \eqref{eq:Cphi}. Positivity follows from \(\rho>0\) and \(H>0\) off \(F\). Finiteness also follows from
\[
 C_\phi\le
 \left(d\int\rho\,dw\right)^{1/2}
 \left(\int\rho\,\tr H^{-2}\,dw\right)^{1/2}
 =\sqrt{3d\,\E\tau}.
\]
\end{proof}

The second flux is explicit:
\begin{equation}\label{eq:segment-flux}
 \nu_S=\tfrac12(\delta_{e_1}+\delta_{-e_1}),\qquad
 S(dx,dy)=(1-|x|)_+\,dx\,\delta_0(dy)\,e_1e_1^\top.
\end{equation}
The triangular kernel on \(\R\) satisfies
\[
 \tfrac12[(1-|x|)_+]''=
 \tfrac12(\delta_{-1}+\delta_1)-\delta_0.
\]
Consequently
\begin{equation}\label{eq:segment-identities}
 \tfrac12\divv\divv S=\nu_S-\delta_0,\qquad
 \int S=e_1e_1^\top,\qquad H:S=0.
\end{equation}
The last identity follows from the kernel of \(H\) on \(F\), and
\(\phi=0\) on the entire support of \(S\).

\section{Exact-marginal recovery and the unique concentrated covariance}\label{sec:recovery}

Set
\begin{equation}\label{eq:curve}
 Z=\E\tau+2,\qquad
 \mu_t=\frac{\rho(w)\,dw+(1-t)(\delta_z+\delta_0)
                    +t(\nu_0+\nu_S)}{Z},\quad0\le t\le1.
\end{equation}
These are probabilities because \(\int\rho=\E\tau\). Their mean is constant. They are supported in \(\overline\Omega\), and their interior density \(\rho/Z\) is fixed and positive almost everywhere. The curve is affine in finite measures, hence Lipschitz in total variation.

The stationary matrix measure \(dt(Q_0+S)/Z\) already gives its Fokker--Planck evolution. We next construct integrable positive matrix \emph{densities} with the same evolution. This is the step that proves It\^o feasibility.

\begin{lemma}[A bounded positive reweighting]\label{lem:reweight}
Let \(\nu\) have full support on \(\partial B(0,2)\) and mean \(z\in B(0,2)\). There are a probability \(\kappa_0\) of mean zero and constants \(0<c\le C<\infty\) such that
\[
 c\nu\le\kappa_0\le C\nu.
\]
\end{lemma}

\begin{proof}
Choose \(d+1\) small disjoint spherical patches whose conditional barycentres form a simplex containing zero strictly. This is possible by choosing patches near the vertices of a simplex containing zero and then shrinking them; full support makes all their masses positive. Their normalized restrictions have bounded densities relative to \(\nu\).

For small \(c>0\), the point \(-cz/(1-c)\) remains in the interior of that simplex. A positive barycentric combination of the normalized restrictions gives a probability \(\kappa_1\) with that mean and bounded density. Then
\(\kappa_0=c\nu+(1-c)\kappa_1\) has mean zero and the required two density bounds.
\end{proof}

\begin{lemma}[Absolutely continuous one-point Bass flux]\label{lem:bass-density}
Let \(\lambda\) be a compactly supported probability with full affine span and mean \(b\). There is a bounded continuous martingale starting at \(b\) and ending with law \(\lambda\), whose law has a Lebesgue density at every time \(0<s<1\). Its integrated covariance flux \(Q\) is a finite positive matrix density and
\[
 \tfrac12\divv\divv Q=\lambda-\delta_b,\qquad
 \int\tr Q=\lambda(|w|^2)-|b|^2.
\]
\end{lemma}

\begin{proof}
By Brenier's theorem~\cite{Brenier}, choose \(F_\lambda=\nabla v\) pushing the standard Gaussian \(\gamma_d\) to \(\lambda\). The potential \(v\) may be chosen finite and globally Lipschitz: its gradient is essentially bounded because the target is compact, and the Gaussian has an everywhere positive density. Let \(P_t\) denote convolution with \(N(0,tI)\), and set
\[
 M_s=\E[F_\lambda(B_1)\mid B_s]
     =\nabla P_{1-s}v(B_s),\quad0\le s<1,
 \qquad M_1=F_\lambda(B_1).
\]
This martingale lies in the convex hull of \(\supp\lambda\). Its covariance coefficient on \(s<1\) is the positive Hessian \(D^2P_{1-s}v(B_s)\).

We verify strict positivity. For a nonzero \(e\), the distribution \(\partial_{ee}v\) is a nonnegative measure. If
\(e^\top D^2P_t v(x)e=0\) for some \(t>0,x\), strict positivity of the Gaussian kernel implies \(\partial_{ee}v=0\) everywhere. Positivity of the full Hessian measure then forces all mixed Hessian components with \(e\) to vanish, so \(\partial_ev\) is constant. This would put \(F_\lambda(B_1)\) in a fixed hyperplane, contradicting full affine span. Thus \(D^2P_tv>0\) everywhere.

The map \(\nabla P_{1-s}v\) is strictly monotone and hence injective; it is also a local diffeomorphism. Its application to the Gaussian \(B_s\) has a Lebesgue density for \(0<s<1\). Integrating the covariance flux over \(s\) preserves absolute continuity, because a spatial Lebesgue-null set is avoided at each such time. The martingale \(L^2\) identity gives finite total trace. Dynkin's formula gives the distributional source equation.
\end{proof}

Apply Lemma~\ref{lem:reweight} to \(\nu_0\), and fix its \(\kappa_0,C\).
For \(0<\varepsilon<1\), put
\begin{equation}\label{eq:conditional-targets}
\begin{split}
 \eta&=\frac{\varepsilon}{4\max(C,1)},\\
 \lambda_0&=(1-\eta)\nu_S+\eta\kappa_0,\\
 \lambda_z&=\nu_0+\frac{\eta}{\varepsilon}(\nu_S-\kappa_0).
\end{split}
\end{equation}
Both are probabilities, with means \(0,z\), respectively. They have full affine span because \(\kappa_0\ge c\nu_0\) and
\(\lambda_z\ge\frac34\nu_0\). Their weighted sum is exact:
\begin{equation}\label{eq:source-balance}
 \lambda_0+\varepsilon\lambda_z=\nu_S+\varepsilon\nu_0.
\end{equation}

\begin{figure}[t]
\centering
\begin{minipage}[c]{.40\textwidth}
\centering
\begin{tikzpicture}[scale=.83,>=Latex,font=\small]
 \fill[Pale] (0,0) circle (2);
 \draw[Ink,thick] (0,0) circle (2);
 \draw[Coral,very thick] (-1,0)--(1,0);
 \fill[Coral] (-1,0) circle (2pt) (0,0) circle (2pt) (1,0) circle (2pt);
 \fill[Blue] (0,1) circle (2.3pt);
 \node[above right,Blue] at (0,1) {\(z\)};
 \node[below] at (-1,0) {\(-e_1\)};
 \node[below] at (0,0) {\(0\)};
 \node[below] at (1,0) {\(e_1\)};
 \node[Coral,above] at (0,0) {\(F\)};
 \node[Teal] at (-.8,1.25) {\(\rho>0\)};
 \node[above] at (0,2.08) {\(\supp\nu_0=\partial\Omega\)};
 \draw[Blue,dashed,->] (0,1) to[out=170,in=75] (-1.62,-.9);
 \node[below,align=center] at (0,-2.15)
  {\(\Omega\setminus F\) is connected\\already in dimension two};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.56\textwidth}
\small
\[
\begin{array}{c@{\quad\longrightarrow\quad}l}
 \delta_0&(1-\eta)\nu_S+\eta\kappa_0\\[5pt]
 \varepsilon\delta_z&
    \varepsilon\nu_0+\eta\nu_S-\eta\kappa_0
\end{array}
\]
\[
 \begin{gathered}
 \text{positive target measures,}\\
 \text{exact conditional means,}\\
 \lambda_0+\varepsilon\lambda_z
     =\nu_S+\varepsilon\nu_0.
 \end{gathered}
\]
Each row is realized by a one-point Bass martingale with an absolutely continuous covariance flux. The small exchange through \(\kappa_0\) gives both targets full affine span.
\end{minipage}
\caption{The finite flat segment and the exact recovery construction. The left panel is the two-dimensional geometry; the dashed tube records an allowed path avoiding \(F\), not a sample trajectory. The right panel gives the signed cancellation inside two positive conditional target laws.}
\label{fig:recovery}
\end{figure}

Let \(Q_\varepsilon\) be the covariance flux supplied by Lemma~\ref{lem:bass-density} for \(\lambda_0\), plus \(\varepsilon\) times the flux for \(\lambda_z\). Then
\begin{equation}\label{eq:Qeps}
\begin{split}
 \tfrac12\divv\divv Q_\varepsilon
   &=\nu_S+\varepsilon\nu_0-\delta_0-\varepsilon\delta_z,\\
 \int\tr Q_\varepsilon&=1+3\varepsilon.
\end{split}
\end{equation}
The trace identity uses \eqref{eq:source-balance} and the facts that
\(\nu_0\) lies on the sphere of radius \(2\), \(\nu_S\) lies at radius \(1\), and \(|z|=1\).

\begin{proposition}[Exact absolutely continuous recovery]\label{prop:recovery}
The curve \eqref{eq:curve} is It\^o-feasible. More precisely,
\begin{equation}\label{eq:recovery-flux}
 Q^{(\varepsilon)}=(1-\varepsilon)Q_0+Q_\varepsilon
\end{equation}
is an integrable positive matrix density satisfying
\[
 \tfrac12\divv\divv Q^{(\varepsilon)}
   =\nu_0+\nu_S-\delta_z-\delta_0,\qquad
 \int\tr Q^{(\varepsilon)}=4.
\]
The field \(a_\varepsilon=Q^{(\varepsilon)}/\rho\) on the diffuse interior part, assigned value zero on \(F\), at \(z\), and on the sphere, is feasible and has total trace \(4/Z\).
\end{proposition}

\begin{proof}
The source and trace equations follow by adding \eqref{eq:Q0-source} and \eqref{eq:Qeps} with the coefficients in \eqref{eq:recovery-flux}. Since \(\rho>0\) almost everywhere, the quotient is defined on the diffuse part of \(m\). Its assigned values make its covariance zero on every atomic and spherical component of \(m\). These assignments change no Lebesgue integral. The source equation is exactly \eqref{eq:FP} for \eqref{eq:curve}, and the trace is integrable. Proposition~\ref{prop:reduction} gives an It\^o realization.
\end{proof}

\subsection{The exact It\^o value}\label{sec:value}

Throughout Sections~\ref{sec:value}--\ref{sec:budget}, \(\mu\) denotes \eqref{eq:curve}. Define
\begin{equation}\label{eq:value}
 V=\frac{C_\phi}{Z},\qquad
 \ad(w)=H(w)^{-2}\quad\text{on the diffuse interior part}.
\end{equation}
Set \(\ad=0\) at \(z\), on \(F\), and on \(\partial\Omega\). These conventions specify its values at every part of \(m\) on which they matter. Although \(J(\ad)=V\), the field \(\ad\) is not feasible.

\begin{theorem}[Exact action deficit and nonattainment]\label{thm:value}
Every feasible covariance field satisfies
\begin{equation}\label{eq:exact-defect}
 V-J(a)=\frac1{2Z}\int_0^1\int_\Omega
       \rho(w)\Frob{H(w)^{1/2}\sqrt{a(t,w)}-H(w)^{-1/2}}^2\,dw\,dt.
\end{equation}
The exact It\^o-restricted value is \(\Vito(\mu)=V\), and it is unattained within the It\^o class. The recovery fields of Proposition~\ref{prop:recovery} satisfy
\begin{equation}\label{eq:recovery-value}
 \sqrt{1-\varepsilon}\,V\le J(a_\varepsilon)<V.
\end{equation}
For every feasible path-dependent It\^o martingale, the analogous deficit identity holds with expectation along the path, restricting the inverse-Hessian term to the diffuse interior part.
\end{theorem}

\begin{proof}
By superposition, every feasible field has a continuous martingale realization. Its path stays in \(\overline\Omega\): this holds at every rational time from the marginal supports and then at every time by continuity. Equation~\eqref{eq:no-point-bracket} and boundary absorption show that its covariance vanishes \(m\)-almost everywhere on the interior atoms and sphere. The remaining part of \(m\) is \(dt\,\rho(w)dw/Z\).

For \(A\succeq0\) and \(H>0\), the exact matrix identity is
\begin{equation}\label{eq:matrix-defect}
 2\tr\sqrt A
  =H:A+\tr H^{-1}
    -\Frob{H^{1/2}\sqrt A-H^{-1/2}}^2.
\end{equation}
No commutation is required; expanding the Frobenius norm and using cyclicity of trace proves the formula.

Test \eqref{eq:FP} with a compactly supported extension of \(\phi\). Since
\(\nu_S(\phi)=\phi(0)=0\), equations \eqref{eq:Cphi} and \eqref{eq:curve} give
\[
 \int H:a\,dm=\frac{C_\phi}{Z}=V.
\]
The inverse trace on the diffuse part also integrates to \(V\). Integrating \eqref{eq:matrix-defect} proves \eqref{eq:exact-defect}. All terms are integrable because \(H\) is bounded, \(a\) has finite trace, and \(C_\phi<\infty\).

Equality forces \(a=\ad\) on the diffuse part and zero elsewhere. But
\begin{equation}\label{eq:trace-gap}
 \int\tr\ad\,dm=\frac3Z,\qquad
 \int\tr a\,dm
 =\mu_1(|w|^2)-\mu_0(|w|^2)=\frac4Z
\end{equation}
for every feasible field. Thus equality is impossible.

By \eqref{eq:recovery-flux}, \(a_\varepsilon\succeq(1-\varepsilon)\ad\) almost everywhere on the diffuse part. Operator monotonicity of the square root gives the lower bound in \eqref{eq:recovery-value}. The upper bound and its strictness have just been proved. Letting \(\varepsilon\downarrow0\) identifies the exact supremum.

For a path-dependent bracket \(\alpha_t\), integrate \eqref{eq:matrix-defect} along \(M_t\) on the diffuse interior part. It\^o's formula gives the same Hessian pairing, while the fixed marginals give the same inverse-trace term. The bracket vanishes at the exceptional points and on the sphere. This proves the path-dependent identity. It excludes an attaining path law directly, and also follows from Proposition~\ref{prop:reduction}.
\end{proof}

\subsection{The relaxed optimizer and universal concentration}\label{sec:relaxation}

We first identify the relaxed problem independently of approximation. A feasible relaxed flux is a finite positive semidefinite matrix measure \(A\) on
\([0,1]\times\overline\Omega\) such that
\begin{equation}\label{eq:relaxed-FP}
 \int D_w^2\psi:dA=2L_\mu(\psi)
\end{equation}
for every smooth compactly supported spatial test. Testing time-dependent quadratic polynomials, with a cutoff equal to one near the ball, fixes its time marginal:
\begin{equation}\label{eq:time-trace}
 (\tr A)(dt,\overline\Omega)=\frac4Z\,dt.
\end{equation}
In fact the full matrix time marginal is fixed by the derivative of
\(\mu_t(ww^\top)\).

The support restriction in this example also follows from the global
relaxed equation. Choose a nonnegative convex \(C^2\) radial function
\(f\) that vanishes on \(\overline\Omega\), has bounded Hessian, and
has strictly positive Hessian on \(\R^d\setminus\overline\Omega\);
one may take \(f(x)=g(|x|)\), where \(g''(r)>0\) for \(r>2\),
\(g''\le1\), and \(g=0\) on \([0,2]\).
For a feasible global covariance measure \(A\), the marginal support
gives \(L_\mu(f)=0\), by bounded-Hessian cutoff approximation.
Thus \(\int D^2f:dA=0\), and positivity forces \(A\) to vanish
outside the closed ball. The relaxed problem here is therefore
exactly the global problem of Section~\ref{gen-sec:relaxation}.

\begin{lemma}[No point or outer-sphere covariance mass]\label{lem:relaxed-support}
Every feasible relaxed flux gives zero mass to each fixed interior spatial point and to \([0,1]\times\partial\Omega\).
\end{lemma}

\begin{proof}
Fix \(c\in\Omega\) and choose \(q\in C_c^\infty(\R^d)\) with \(D^2q(0)=I\). For a smooth nonnegative time test \(\eta\), use
\[
 \psi_r(t,w)=\eta(t)r^2q((w-c)/r).
\]
Since \(\mu_t\) is affine with a finite signed derivative, the right side of \eqref{eq:relaxed-FP} is \(O(r^2)\). The spatial Hessian is uniformly bounded and supported in a ball of radius \(O(r)\). Its \(A\)-integral tends to
\(\int\eta(t)\tr A(dt,\{c\})\): the value at \(c\) is \(I\), and finiteness makes the contribution of the shrinking punctured neighborhood tend to zero. Thus this trace vanishes. Positivity gives \(A(dt,\{c\})=0\).

For the sphere, choose a smooth convex nondecreasing function \(\theta\), zero on \((-\infty,-1]\), with \(\theta'(0),\theta''(0)>0\). Such a function is obtained by twice integrating a nonnegative smooth bump positive at zero and supported in \((-1,1)\). Near the ball define
\[
 q_r(w)=r\theta((|w|-2)/r).
\]
It vanishes on \(|w|\le2-r\), so it is smooth at the origin. Extend it by a cutoff equal to one near \(\overline\Omega\). Its Hessian is positive semidefinite on the ball. On the sphere, its normal eigenvalue is \(\theta''(0)/r\) and every tangential eigenvalue is \(\theta'(0)/2\).

For small \(r\), all interior source and sink atoms have \(q_r=0\). Thus
\[
 \int\eta(t)D^2q_r:dA
   =\frac{2r\theta(0)}Z\int_0^1\eta(t)\,dt.
\]
The left side dominates a fixed positive multiple of
\(\int\eta(t)\tr A(dt,\partial\Omega)\). Let \(r\downarrow0\).
\end{proof}

Decompose \(A=a\,m+A^s\) relative to \(m\). Define the relaxed reward by
\begin{equation}\label{eq:relaxed-action}
 \overline J(A)=\int\tr\sqrt a\,dm.
\end{equation}
The singular part has zero reward, which is the recession value of the square-root action. Lemma~\ref{lem:relaxed-support} implies that \(a\) vanishes on the atomic and spherical parts of \(m\). Its remaining part is relative to
\(dt\,\rho(w)dw/Z\).

\begin{theorem}[Unique relaxed full-marginal optimizer]\label{thm:relaxed}
Among all finite positive matrix measures supported in
\([0,1]\times\overline\Omega\) satisfying \eqref{eq:relaxed-FP}, the unique maximizer of \(\overline J\) is
\begin{equation}\label{eq:relaxed-optimum}
 \Ast=\frac{dt}{Z}(Q_0+S).
\end{equation}
Its value is \(V\). It belongs to the weak closure of genuine feasible It\^o covariance fluxes.
\end{theorem}

\begin{proof}
Testing with \(\phi\) fixes the Hessian pairing:
\[
 \int H:dA=V.
\]
On the diffuse part, \eqref{eq:matrix-defect} implies
\[
 2\overline J(A)
 \le\int H:a\,dm+\int_{\mathrm{diffuse}}\tr H^{-1}\,dm
 \le\int H:dA+V=2V.
\]
The second inequality uses \(H\succeq0\) on the whole ball. Equality in the first requires \(a=\ad\); equality in the second requires \(H:A^s=0\).

Since \(H>0\) off \(F\) and has kernel exactly \(\R e_1\) on \(F\), positivity forces \(A^s\) to be a scalar positive measure supported on \(F\), multiplied by \(e_1e_1^\top\). Subtracting the equation for \(dtQ_0/Z\) from \eqref{eq:relaxed-FP} gives
\[
 \tfrac12\divv\divv A^s
   =\frac{dt}{Z}(\nu_S-\delta_0).
\]
This equation determines the segment measure uniquely. Indeed, for every smooth time test, the difference of two solutions is a finite signed measure on the axial line whose second derivative is zero. It is an affine distribution, hence zero as a finite measure on \(\R\). Equation~\eqref{eq:segment-identities} supplies the solution \(dtS/Z\).

The measure in \eqref{eq:relaxed-optimum} is feasible and has reward \(V\). The recovery fluxes \eqref{eq:recovery-flux}, together with Theorem~\ref{thm:concentration} below, show that it is the weak limit of genuine feasible It\^o fluxes.
\end{proof}

\begin{theorem}[Every maximizing covariance sequence]\label{thm:concentration}
Let \(a_n\) be any feasible fields with \(J(a_n)\to V\). Then
\begin{align}
 a_n&\longrightarrow\ad\quad\text{in }m\text{-measure},\label{eq:sequence-density}\\
 \sqrt{a_n}&\rightharpoonup\sqrt{\ad}\quad\text{in }L^2(m),\label{eq:sequence-root}\\
 a_nm&\rightharpoonup\Ast\quad\text{as finite matrix measures},\label{eq:sequence-flux}\\
 \int(\sqrt{a_n}-\sqrt{\ad})^2\,dm
     &\longrightarrow\frac{e_1e_1^\top}{Z}.\label{eq:sequence-loss}
\end{align}
In particular the covariance fields are not uniformly integrable, and their square roots do not converge strongly in \(L^2(m)\).
\end{theorem}

\begin{proof}
Theorem~\ref{thm:relaxed} identifies the unique entire relaxed optimizer
as \(\Ast=\ad m+dtS/Z\). The general convergence and exact matrix-loss
conclusions of Theorem~\ref{gen-thm:defect} therefore give
\eqref{eq:sequence-density}--\eqref{eq:sequence-loss}, because
\[
 \Gamma=\int a_n\,dm-\int\ad\,dm
          =\frac1Z\int S=\frac{e_1e_1^\top}{Z}.
\]
In addition, \eqref{eq:exact-defect} gives a local strong conclusion:
on every compact subset of \(\Omega\setminus F\), the Hessian has a
positive lower bound, so
\[
 \sqrt{a_n}\longrightarrow H^{-1}
 \quad\hbox{strongly in }L^2
\]
with respect to the diffuse part of \(m\) restricted to that set.
All feasible fields vanish on the atomic and spherical parts.

Uniform integrability of \(a_n\), together with convergence in measure,
would give strong \(L^1\) convergence to \(\ad\), contradicting the
trace difference \(1/Z\). The same exact matrix loss excludes strong
global \(L^2\) convergence of the roots.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 box/.style={draw=Ink,rounded corners=2pt,fill=Pale,align=center,
              minimum height=12mm,text width=52mm}]
 \node[box] (an) at (0,0) {\(a_n\,m\)\\total trace \(4/Z\)};
 \node[box] (ast) at (7,0)
   {\(\displaystyle\Ast=\ad m+\frac{dt}{Z}S\)\\total trace \(4/Z\)};
 \node[box] (dn) at (0,-2.8)
   {\(a_n\)\\\(\|\sqrt{a_n}\|_2^2=4/Z\)};
 \node[box] (dd) at (7,-2.8)
   {\(\ad=H^{-2}\) on the diffuse part\\\(\|\sqrt{\ad}\|_2^2=3/Z\)};
 \draw[->,thick,Blue] (an)--(ast);
 \node[Blue,align=center] at (3.5,1.1)
     {weak convergence of\\finite matrix measures};
 \draw[->,thick,Teal] (dn)--(dd);
 \node[Teal,align=center] at (3.5,-1.65)
     {convergence in\\occupation measure};
 \draw[->,Ink] (dn)--node[left]{multiply by \(m\)}(an);
 \draw[->,Ink] (ast)--node[right,align=left]
     {take the density\\relative to \(m\)}(dd);
 \node[align=center,Coral] at (3.5,-4.3)
  {\(\displaystyle
    \lim_n\int(\sqrt{a_n}-\sqrt{\ad})^2\,dm
        =\frac{e_1e_1^\top}{Z}
    \quad\text{and}\quad \tfrac12\divv\divv S=\nu_S-\delta_0.\)};
\end{tikzpicture}
\caption{The two exact limits of every maximizing covariance sequence. The weak matrix-measure limit retains the segment flux required by the marginal evolution. The limit in occupation measure has smaller covariance energy and does not solve that evolution.}
\label{fig:concentration}
\end{figure}

\section{An optimizer with one jump and the impossibility of continuous attainment}\label{sec:jumps}

Let \(M\) be any c\`adl\`ag martingale with the prescribed laws
\eqref{eq:curve}. Its paths stay in the closed ball, so it is bounded.
Write
\[
 d\langle M^c\rangle_t=\alpha_t\,dt+dA_t^s,
 \qquad dA^s\perp dt.
\]
Its reward is the general action \eqref{gen-eq:value}. The continuous
covariance measure and jump-chord measure are those in
\eqref{gen-eq:continuous-measure}--\eqref{gen-eq:chord-measure};
write them as \(A_M^c,A_M^j\) in this section. Their sum is feasible
and has total trace \(4/Z\). For a smooth function \(q\), set
\[
 R_q(w,h)=q(w+h)-q(w)-\nabla q(w)\cdot h.
\]
Taylor's formula gives
\begin{equation}\label{eq:jump-FP}
 \int D_w^2\psi:d(A_M^c+A_M^j)=2L_\mu(\psi).
\end{equation}
The construction below realizes the entire measure \(\Ast\).

\begin{theorem}[C\`adl\`ag attainment and impossibility of continuous attainment]\label{thm:jump}
Among all c\`adl\`ag martingales with the prescribed laws \eqref{eq:curve},
\[
 \max_M\cJ(M)=V.
\]
There is an explicit optimizer with at most one jump. Its continuous and jump fluxes are
\begin{equation}\label{eq:jump-optimal-fluxes}
 A_M^c=\frac{dt}{Z}Q_0,\qquad
 A_M^j=\frac{dt}{Z}S,
 \qquad
 \E\sum_{0<t\le1}\Delta M_t\Delta M_t^\top
       =\frac{e_1e_1^\top}{Z}.
\end{equation}
Every c\`adl\`ag optimizer satisfies \(A_M^c+A_M^j=\Ast\). No continuous martingale attains the value, even when its continuous bracket is allowed a singular part.
\end{theorem}

\begin{proof}
\emph{The exact deficit for general c\`adl\`ag competitors.}

The continuous bracket gives no mass to a fixed spatial point, by the semimartingale occupation formula. Boundary points are absorbing, as before. Consequently the absolutely continuous bracket density \(\alpha_t\) contributes only on the diffuse interior part of the prescribed occupation measure. Values at \(M_t\) and \(M_{t-}\) agree for Lebesgue-almost every time.

Apply It\^o's formula to \(\phi\). Its gradient and Hessian are bounded on the ball, so the martingale integral has mean zero and the Taylor remainders are absolutely integrable. The endpoint identity is
\[
 V=\E\int_0^1H(M_{t-}):\alpha_t\,dt
   +\E\int_0^1H(M_{t-}):dA_t^s
   +2\E\sum_{0<t\le1}R_\phi(M_{t-},\Delta M_t).
\]
The last two terms are nonnegative because \(H\succeq0\) and \(\phi\) is convex on the ball. The inverse-Hessian term on the diffuse part still integrates to \(V\). Integrating \eqref{eq:matrix-defect} therefore gives the exact formula
\begin{equation}\label{eq:cadlag-deficit}
\begin{split}
 V-\cJ(M)
  ={}&\frac12\E\int_{\{t:M_{t-}\in\Omega\setminus(F\cup\{z\})\}}
      \Frob{H(M_{t-})^{1/2}\sqrt{\alpha_t}
                    -H(M_{t-})^{-1/2}}^2\,dt\\
    &+\frac12\E\int_0^1H(M_{t-}):dA_t^s
      +\E\sum_{0<t\le1}R_\phi(M_{t-},\Delta M_t).
\end{split}
\end{equation}
This proves the upper bound for the entire c\`adl\`ag class.

\smallskip\noindent\emph{An explicit optimizer.}

Write \(T_0=\E\tau\), so \(Z=T_0+2\). The probability curve
\[
 \mu_t^D=\frac{\rho(w)\,dw+(1-t)\delta_z+t\nu_0}{T_0+1}
\]
has the feasible covariance field \(H^{-2}\) on its diffuse interior part and zero at \(z\), on \(F\), and on the outer sphere. Indeed its covariance flux is \(dtQ_0/(T_0+1)\), whose source is exactly the derivative of this curve by \eqref{eq:Q0-source}. Its integrated trace is \(3/(T_0+1)\). Superposition supplies a bounded continuous It\^o martingale \(D\) with these marginals and action \(C_\phi/(T_0+1)\).

Independently, let \(U\) be uniform on \([0,1]\), and let \(\epsilon\) take values \(\pm1\) with equal probabilities, independently of \(U\). Set
\[
 J_t=\epsilon e_1\one_{\{U\le t\}}.
\]
In the natural filtration of \(J\), the sign is first revealed at the jump. Before that jump its conditional mean is zero, so \(J\) is a bounded martingale. Its law is \((1-t)\delta_0+t\nu_S\). This elementary one-jump marginal curve is the scalar continuous-martingale obstruction discussed after Corollary~5.3 of~\cite{HT}.

Choose the initial branch independently, using \(D\) with probability \((T_0+1)/Z\) and \(J\) with probability \(1/Z\), and reveal this branch at time zero. The mixture is a martingale with exactly the laws \eqref{eq:curve}. Its continuous action equals
\[
 \frac{T_0+1}{Z}\frac{C_\phi}{T_0+1}=V.
\]
It has at most one jump. Its continuous flux is \(dtQ_0/Z\). For the jump branch, uniformity of \(U\) and the two equally likely signs give
\[
 2\E_\epsilon\int_0^1(1-s)
       \delta_{s\epsilon e_1}\,e_1e_1^\top\,ds=S.
\]
After multiplication by \(dt/Z\), this proves the second identity in \eqref{eq:jump-optimal-fluxes}; the last identity follows by integration. The jump remainder for \(\phi\) is zero because the entire jump chord lies in its flat segment. Figure~\ref{fig:jump-chord} shows the source of the triangular flux.

\smallskip\noindent\emph{Uniqueness of the combined flux and exclusion of continuous optimizers.}

For any competitor, let \(\bar\alpha(t,w)=\E[\alpha_t\mid M_t=w]\). The positive measure \(A_M^c+A_M^j\) dominates \(\bar\alpha\,m\). Conditional concavity and operator monotonicity of the square root show that
\[
 \cJ(M)
 \le\int\tr\sqrt{\bar\alpha}\,dm
 \le\overline J(A_M^c+A_M^j)\le V.
\]
If \(M\) attains \(V\), all inequalities are equalities. Theorem~\ref{thm:relaxed} identifies its combined flux as \(\Ast\).

Suppose an optimizer were continuous.
Equality in \eqref{eq:cadlag-deficit} makes its absolutely continuous
bracket \(H^{-2}(M_t)\,dt\) away from \(F\) and the held atom \(z\).
It also gives \(\int H(M_t):dA_t^s=0\) almost surely.
Since \(H\) is positive definite off \(F\), the singular continuous
bracket is supported on times spent in \(F\). The no-point-bracket
identity \eqref{eq:no-point-bracket} removes covariance at \(z\).
Thus, locally in \(\Omega\setminus F\) and before absorption at the
outer sphere, Brownian representation gives
\begin{equation}\label{eq:sticky-limit}
 dM_t=H(M_t)^{-1}\one_{\{M_t\ne z\}}\,dW_t.
\end{equation}

Apply It\^o's formula to \(C-\log|\nabla\phi(M)|\) until approaching
\(F\). Its drift is the nonpositive expression
\eqref{eq:log-generator}, multiplied by \(\one_{\{M_t\ne z\}}\).
Holding at \(z\) therefore preserves polarity. Conditional optional
stopping at a deterministic time, first restricting to bounded
initial Lyapunov values, shows that a trajectory outside \(F\) at
that time cannot subsequently reach \(F\). A countable union over
rational times shows that, once a trajectory leaves \(F\), it
cannot return.

The prescribed laws charge \(F\) only at \(0,e_1,-e_1\).
Fubini gives
\begin{equation}\label{eq:segment-occupation}
 \int_0^1\one_{\{M_t\in F\setminus\{0,e_1,-e_1\}\}}\,dt=0
 \quad\hbox{almost surely}.
\end{equation}
A continuous trajectory that remains in \(F\) on an interval must
therefore be constant. Otherwise it reaches a relatively open
subinterval of \(F\setminus\{0,e_1,-e_1\}\), whose inverse image
contains a time interval of positive length, contradicting
\eqref{eq:segment-occupation}.

Initially the only mass on \(F\) is at zero. A path starting outside
\(F\) cannot reach either endpoint by polarity. A path starting at
zero cannot reach an endpoint while remaining in \(F\), and cannot
return after leaving it. Consequently
\(\Pp(M_t=e_1)=\Pp(M_t=-e_1)=0\) for every \(t>0\).
Equation~\eqref{eq:curve} requires both probabilities to equal
\(t/(2Z)>0\). This contradiction excludes every continuous optimizer,
including those with singular continuous brackets.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
 \begin{scope}[xscale=2.3,yscale=1.7]
  \draw[->,Ink] (-.08,0)--(1.2,0) node[right]{\(t\)};
  \draw[->,Ink] (0,-.15)--(0,1.3);
  \draw[Teal,very thick] (0,0)--(.62,0);
  \draw[Teal,very thick] (.62,1)--(1.05,1);
  \draw[Teal,dashed,->] (.62,.1)--(.62,.9);
  \filldraw[draw=Teal,fill=white,thick] (.62,0) circle[radius=1.5pt];
  \fill[Teal] (.62,1) circle[radius=1.5pt];
  \node[left] at (0,1) {\(e_1\)};
  \node[below] at (0,0) {\(0\)};
  \node[below] at (.62,0) {\(U\)};
  \node[below] at (1.05,0) {\(1\)};
  \node[align=center] at (.5,1.65) {one jump path\\ \(\epsilon=1\)};
  \node[align=center] at (.5,-.7)
    {\(J_t=\epsilon e_1\one_{\{U\le t\}}\)\quad\(U\sim\mathrm{Unif}[0,1]\)};
 \end{scope}
 \begin{scope}[shift={(8.2,0)},xscale=1.7,yscale=1.7]
  \fill[Coral!12] (-1,0)--(0,1)--(1,0)--cycle;
  \draw[->,Ink] (-1.2,0)--(1.25,0) node[right]{\(x\)};
  \draw[->,Ink] (0,-.15)--(0,1.3);
  \draw[Coral,very thick] (-1,0)--(0,1)--(1,0);
  \node[below] at (-1,0) {\(-1\)};
  \node[below left] at (0,0) {\(0\)};
  \node[below] at (1,0) {\(1\)};
  \node[above right] at (0,1) {\(1\)};
  \node[align=center] at (0,1.65) {density of the\\ axial chord flux};
  \node[align=center] at (0,-.7)
    {\(S=(1-|x|)_+\,dx\,\delta_0(dy)\,e_1e_1^\top\)};
 \end{scope}
\end{tikzpicture}
\caption{The one-jump optimizer realizes the singular covariance flux. A positive mark is shown on the left; the negative mark has equal probability. Averaging their Taylor chord weights \(2(1-s)\) gives the triangular density on the right. The chord variable fills the segment in the Hessian pairing, while the marginal law of the jump process is supported on \(0,e_1,-e_1\).}
\label{fig:jump-chord}
\end{figure}

\begin{corollary}[The closest-Brownian cost and its path classes]
\label{cor:brownian}\label{cor:jump-brownian}
For the curve \eqref{eq:curve},
\begin{equation}\label{eq:brownian-distance}
 \inf_{\substack{M\ \mathrm{It\hat o}\\W\ \mathrm{Brownian}}}
       \E\tr[M-W]_1
 =\min_{\substack{M\ \mathrm{c\grave adl\grave ag}\\W\ \mathrm{Brownian}}}
       \E\tr[M-W]_1
 =\frac4Z+d-2V.
\end{equation}
Both processes use a common filtration, with enlargement allowed.
The cost uses full quadratic variation, including squared jumps,
and does not include an initial-position cost.
The It\^o infimum is unattained. The c\`adl\`ag minimum is attained
by the one-jump optimizer, while every continuous competitor has
strictly larger cost, including those with singular brackets.
\end{corollary}
\begin{proof}
Lemma~\ref{gen-lem:polar} identifies the best Brownian coupling of
each martingale with its reward. Here the endpoint covariance energy
is \(4/Z\), so the cost is \(4/Z+d-2\cJ(M)\).
The exact It\^o recovery in Proposition~\ref{prop:recovery} and
Theorem~\ref{thm:value} gives its unattained infimum.
Theorem~\ref{thm:jump} supplies the attained c\`adl\`ag value and
excludes equality throughout the continuous class.
\end{proof}
\section{Optimal calibration on refining maturity grids}\label{sec:grids}

Let \(\Pi_n=\{0=t_0^n<\cdots<t_{N_n}^n=1\}\), with
\(|\Pi_n|\to0\). On each interval choose a two-endpoint martingale Benamou--Brenier optimizer between the prescribed laws, rescaled to the length of that interval. The endpoint existence theorem~\cite{BBHK} applies because the curve is It\^o-feasible and therefore increasing in convex order. Concatenate the optimizers using their conditional transition laws. The resulting continuous martingale \(M^n\) maximizes the sum of the interval actions among all It\^o martingales satisfying the node constraints. Write its value as \(V_n\).

For any It\^o martingale \(N\), choose a Brownian representation
\(dN_t=\sqrt{\alpha_t}\,dW_t\), and define its covariance and cross-covariance occupation measures by
\begin{equation}\label{eq:joint-measures}
\begin{split}
 A_N(B)&=\E\int_0^1\one_B(t,N_t)\alpha_t\,dt,\\
 C_N(B)&=\E\int_0^1\one_B(t,N_t)\sqrt{\alpha_t}\,dt,\\
 m_N(dt,dw)&=dt\,\law(N_t)(dw).
\end{split}
\end{equation}
These definitions depend only on the bracket density and its positive square root. In particular \(\int\tr C_N=\cJ(N)\).

\begin{theorem}[Values, marginals and fluxes on fine grids]\label{thm:grid}
For every such sequence of partitions and grid optimizers,
\begin{align}
 V_n&\ge V,\qquad V_n\longrightarrow V,\label{eq:grid-value}\\
 \sup_{0\le t\le1}W_2(\law(M_t^n),\mu_t)
     &\le4\sqrt{|\Pi_n|/Z},\label{eq:grid-W2}\\
 A_{M^n}&\rightharpoonup\frac{dt}{Z}(Q_0+S),\label{eq:grid-A}\\
 C_{M^n}&\rightharpoonup
                 \frac{dt}{Z}\rho(w)H(w)^{-1}\,dw.\label{eq:grid-C}
\end{align}
The last two convergences are weak convergences of finite matrix measures.
\end{theorem}

\begin{proof}
Theorem~\ref{gen-thm:grids} already gives \(V_n\ge V\) and \(V_n\to V\). We prove the explicit marginal bound and the two flux limits.

Every \(M^n\) stays in the closed ball: its terminal law is supported there and \(M_t^n=\E[M_1^n\mid\mathcal F_t]\). If \(s\le t\le u\) are consecutive grid times around \(t\), the martingale \(L^2\) identity gives
\[
 W_2(\law(M_t^n),\mu_s)^2
 \le\E|M_t^n-M_s^n|^2
 \le\mu_u(|w|^2)-\mu_s(|w|^2)
 =\frac{4(u-s)}Z.
\]
A genuine full-curve realization gives the same bound between \(\mu_t\) and \(\mu_s\). The triangle inequality proves \eqref{eq:grid-W2}. In particular \(m_n:=m_{M^n}\rightharpoonup m\).

Write \(A_n=A_{M^n}\) and \(C_n=C_{M^n}\). Their masses are uniformly bounded: \(\int\tr A_n=4/Z\), and Cauchy--Schwarz bounds \(\int\tr C_n\). The block matrix measures
\begin{equation}\label{eq:block-measure}
 \Gamma_n=
 \begin{pmatrix}
  A_n&C_n\\ C_n&m_nI
 \end{pmatrix}
 \succeq0
\end{equation}
are positive because their pointwise bracket blocks are
\(\binom{\sqrt{\alpha_t}}I(\sqrt{\alpha_t},I)\,dt\).
Compact support gives a weakly convergent subsequence with limit
\[
 \Gamma=
 \begin{pmatrix}A&C\\C&mI\end{pmatrix}\succeq0.
\]
The Fokker--Planck equation passes to the limit, so \(A\) is a feasible relaxed flux.

Block positivity first gives \(C\ll m\): on an \(m\)-null set, its lower diagonal block is zero and positivity forces the cross block to be zero. Write \(C=c\,m\), where \(c\) is symmetric positive semidefinite. Taking Radon--Nikodym derivatives and a Schur complement gives
\begin{equation}\label{eq:schur}
 A_{\mathrm{ac}}=a\,m,\qquad a\succeq cc^\top.
\end{equation}
Lemma~\ref{lem:relaxed-support} makes \(c=0\) on the atomic and spherical parts. On the diffuse part,
\[
 2\tr c\le H:(cc^\top)+\tr H^{-1}
           \le H:a+\tr H^{-1}.
\]
Integrating and using \(\int H:dA=V\) gives
\[
 \lim V_n=\int\tr c\,dm\le V
\]
along this subsequence. The lower bound \(V_n\ge V\) proves \eqref{eq:grid-value}.

All inequalities in the preceding argument must now be equalities. The completed square implies \(c=H^{-1}\) on the diffuse part. The absolutely continuous Schur residual in \eqref{eq:schur} is annihilated by \(H\), so it vanishes there. Every remaining positive covariance measure is supported on \(F\) and takes values in \(\R e_1e_1^\top\). The source equation identifies it as \(dtS/Z\), exactly as in Theorem~\ref{thm:relaxed}. Thus the two limits are those in \eqref{eq:grid-A}--\eqref{eq:grid-C}. They are independent of the chosen subsequence, so the entire sequences converge.
\end{proof}

\subsection{Failure of compactness on continuous path space}\label{sec:paths}

\begin{theorem}[No continuous-path subsequence]\label{thm:path}
Let \(N^n\) be either exact-marginal It\^o martingales for
\eqref{eq:curve} with \(\cJ(N^n)\to V\), or optimal finite-grid
calibrations from Theorem~\ref{thm:grid}.
Their laws have no weakly convergent subsequence on
\(C([0,1];\R^d)\) with its uniform topology.
\end{theorem}
\begin{proof}
Suppose such a subsequence converged. Couple each \(N^n\) to a
Brownian motion \(W^n\) realizing its reward by
Lemma~\ref{gen-lem:polar}. The Brownian laws are tight, so the joint
laws have a further weak limit \((N,W)\) with continuous paths.
All \(N^n\) stay in the closed ball, since their terminal laws are
supported there. Thus their terminal second moments are uniformly
integrable.

The closure proof of Lemma~\ref{gen-lem:compact}, applied on a
countable dense set, makes \(N\) a martingale and \(W\) Brownian in
their common filtration. The limiting \(N\)-marginals are \(\mu_t\):
they are exact in the first case and converge uniformly in \(W_2\)
by \eqref{eq:grid-W2} in the second. Terminal product expectations
converge, giving
\[
 \E[N_1\cdot W_1]=\lim_n\cJ(N^n)=V.
\]
The Brownian coupling bound implies \(\cJ(N)\ge V\).
Theorem~\ref{thm:jump} gives the reverse inequality and excludes
continuous equality. This contradiction proves the assertion.
\end{proof}

\begin{corollary}[No compactness under singular continuous clocks]
\label{cor:singular-path}
Let \(N^n\) be any continuous martingales with the prescribed laws
\eqref{eq:curve}, allowing arbitrary singular continuous brackets.
If \(\cJ(N^n)\to V\), their laws have no weakly convergent
subsequence on \(C([0,1];\R^d)\) with its uniform topology.
\end{corollary}
\begin{proof}
Lemma~\ref{gen-lem:polar} linearizes the reward for this entire
class, and the limiting argument in Theorem~\ref{thm:path}
uses only bounded terminal laws and continuity of the proposed
limit. The same contradiction with Theorem~\ref{thm:jump}
therefore applies.
\end{proof}
\section{A positive gap for every fixed covariance budget}\label{sec:budget}

Let \(\Phi:[0,\infty)\to[0,\infty)\) be finite, convex and nondecreasing, with \(\Phi(0)=0\) and \(\Phi(s)/s\to\infty\). For \(C<\infty\), consider the feasible budget class
\[
 \cA_{\Phi,C}
   =\left\{a\text{ feasible}:\int\Phi(\tr a)\,dm\le C\right\}.
\]

\begin{theorem}[Every fixed feasible budget has a positive gap]\label{thm:budget}
If \(\cA_{\Phi,C}\ne\varnothing\), it has a unique maximizing covariance field and an attained value \(V_{\Phi,C}<V\).

More explicitly, choose \(K>0\) with \(\Phi(K)>0\) and
\[
 \frac{CK}{\Phi(K)}\le\frac1{4Z}.
\]
Choose \(r>0\) so small that
\[
 K m_r\le\frac1{4Z},\qquad
 m_r=\frac1Z\int_{\{0<\dist(w,F)<r\}}\rho(w)\,dw.
\]
Set
\[
 h_r=\min_{\substack{w\in\overline\Omega\\\dist(w,F)\ge r}}
                          \lambda_{\min}H(w)>0.
\]
Then
\begin{equation}\label{eq:budget-gap}
 V-J(a)\ge
 \frac{h_r}{8Z(2+\sqrt3)^2}
 \quad\text{for every }a\in\cA_{\Phi,C}.
\end{equation}
\end{theorem}

\begin{proof}
The superlinear budget gives uniform integrability of the covariance fields. The positive feasible class and its budget sublevel are weakly closed in \(L^1(m)\), so Dunford--Pettis gives weak compactness. The action is norm-continuous on positive fields: the matrix square-root inequality
\[
 \|\sqrt A-\sqrt B\|_{\mathrm F}^2\le\|A-B\|_*
\]
and Cauchy--Schwarz give continuity after integration. A continuous concave functional is weakly upper semicontinuous. Hence the maximum is attained. Strict concavity of \(A\mapsto\tr\sqrt A\) gives uniqueness up to \(m\)-null sets. These are also the fixed-budget selection conclusions of~\cite{FMC}.

For the quantitative estimate, monotonicity of \(\Phi(s)/s\) yields
\[
 \int_{\{0<\dist(w,F)<r\}}\tr a\,dm
 \le K m_r+\frac{CK}{\Phi(K)}
 \le\frac1{2Z}.
\]
Every feasible field has trace \(4/Z\), whereas \(\ad\) has trace \(3/Z\). Thus the integral of \(\tr a-\tr\ad\) outside the tube is at least \(1/(2Z)\). On that complement, \eqref{eq:exact-defect} gives
\[
 \|(\sqrt a-\sqrt{\ad})\one_{\mathrm{outside}}\|_2^2
 \le\frac{2[V-J(a)]}{h_r}.
\]
The trace difference is the Frobenius inner product of
\(\sqrt a-\sqrt{\ad}\) and \(\sqrt a+\sqrt{\ad}\), integrated on that set. Therefore
\[
 \frac1{2Z}
 \le\sqrt{\frac{2[V-J(a)]}{h_r}}\,
        \frac{2+\sqrt3}{\sqrt Z}.
\]
Squaring proves \eqref{eq:budget-gap}, and in particular strictness.
\end{proof}

\section{Analytic regularization and instability of continuous optimizers}
\label{gen-sec:analytic}

We first give a regularization statement with hypotheses that can be
checked directly on a compact covariance measure. It will then apply
to the necessary-jump construction of Sections~\ref{sec:potential}--\ref{sec:jumps}.

\begin{lemma}[Globally regular covariance after Gaussian smoothing]
\label{gen-lem:analytic-regularization}
Suppose \(\mu_t=(1-t)\mu_0+t\mu_1\), \(0\le t\le1\), is supported
in \(\overline B(0,R)\), and a finite positive matrix measure \(Q\)
supported in that ball satisfies
\(\tfrac12\operatorname{div}\operatorname{div}Q=\mu_1-\mu_0\).
Assume there is a fixed absolutely continuous positive measure
\(\zeta\le\mu_t\) for all \(t\), whose density is positive almost everywhere on an annulus
\(r_1<|x|<R\). Suppose, for some \(r_0<R\),
\begin{equation}\label{gen-eq:outer-domination}
 Q\big|_{\{|x|>r_0\}}\preceq C\zeta I.
\end{equation}
For \(\varepsilon>0\), define
\begin{equation}\label{gen-eq:analytic-field}
 p_t^\varepsilon=\mu_t*\gamma_{\varepsilon(1+t)},\qquad
 a_t^\varepsilon(x)=
   \frac{Q*\gamma_{\varepsilon(1+t)}(x)}{p_t^\varepsilon(x)}
       +\varepsilon I.
\end{equation}
Then \(p^\varepsilon\) is everywhere positive and real analytic in
\((t,x)\). The covariance \(a^\varepsilon\) is also real analytic and,
for every fixed \(\varepsilon\), satisfies
\[
 \varepsilon I\preceq a_t^\varepsilon(x)\preceq C_\varepsilon I
 \qquad(0\le t\le1,\ x\in\R^d).
\]
Every spatial derivative of \(a^\varepsilon\) is bounded uniformly in
\((t,x)\). There is a unique strong Markov It\^o diffusion with this
field and initial density \(p_0^\varepsilon\), and its full marginal
curve is \(p_t^\varepsilon dx\).

Its action converges to the covariance-measure action:
\begin{equation}\label{gen-eq:analytic-action-limit}
 \int_0^1\!\int\tr\sqrt{a_t^\varepsilon(x)}
                  p_t^\varepsilon(x)\,dx\,dt
    \longrightarrow\mathcal F(dt\,\mu_t,dt\,Q).
\end{equation}
For each \(\varepsilon>0\), the left side is strictly larger than the
right side.
\end{lemma}

\begin{proof}
The covariance numerator in \eqref{gen-eq:analytic-field} is positive,
and the added heat term proves the lower bound. Analyticity follows
by differentiating the Gaussian convolutions of the compactly
supported measures. Their denominator is strictly positive. The
Fokker--Planck equation follows by the same calculation as
\eqref{gen-eq:mollified-covariance}.

We prove the global upper bound, including Gaussian tails. Split
\(Q=Q^{\rm in}+Q^{\rm out}\) at radius \(r_0\). By
\eqref{gen-eq:outer-domination}, the outer convolution divided by
\(p_t^\varepsilon\) is at most \(CI\). Choose
\(r_2\in(\max(r_0,r_1),R)\) and a radius \(b>0\) so small that
\(r_2-b>r_0\) and every ball \(B(r_2\theta,b)\),
\(\theta\in\mathbb S^{d-1}\), lies in the stated annulus. Positivity
of the density and continuity of translations in \(L^1\) give
\[
 \inf_{\theta\in\mathbb S^{d-1}}
                 \zeta(B(r_2\theta,b))=:c_b>0.
\]
For \(x\ne0\), use the ball in direction \(\theta=x/|x|\).
Writing \(s=\varepsilon(1+t)\), its contribution to the denominator
is at least
\[
 c_b(2\pi s)^{-d/2}
 \exp\left(-\frac{|x|^2}{2s}
       +\frac{(r_2-b)|x|}{s}-\frac{(r_2+b)^2}{2s}\right).
\]
The trace of the inner numerator is at most
\[
 \tr Q^{\rm in}(\R^d)(2\pi s)^{-d/2}
     \exp\left(-\frac{|x|^2}{2s}+\frac{r_0|x|}{s}\right).
\]
Their ratio is bounded uniformly in \(x\) and
\(s\in[\varepsilon,2\varepsilon]\), and decays exponentially as
\(|x|\to\infty\). This proves the upper bound.

For completeness, cancellation of the leading Gaussian factor also
gives global derivative bounds. For a finite measure \(\eta\) supported
in \(\overline B(0,R)\), write
\[
 \eta*\gamma_s(x)=(2\pi s)^{-d/2}e^{-|x|^2/(2s)}
      \int e^{x\cdot y/s-|y|^2/(2s)}\,\eta(dy).
\]
Every spatial derivative of order \(k\) of the final integral is
bounded in absolute value by \((R/s)^k\) times the same positive
integral, using the trace for a matrix measure. The quotient already
has a global bound. Repeated quotient differentiation therefore bounds
all its spatial derivatives uniformly for
\(s\in[\varepsilon,2\varepsilon]\). The positive square root of
\(a^\varepsilon\) is globally Lipschitz: differentiating its square
gives a Sylvester equation, whose inverse is uniformly bounded on the
matrix interval \([\sqrt\varepsilon I,\sqrt{C_\varepsilon}I]\).
The SDE consequently has a unique global strong solution and is
strong Markov. Superposition applied to the displayed
Fokker--Planck solution, followed by uniqueness in law, identifies all
of its marginals.

Spatial convolution is a Markov kernel on spacetime, leaving the time
coordinate fixed. Lemma~\ref{gen-lem:affinity} shows that it does not
decrease \(\mathcal F\), and adding
\(\varepsilon p^\varepsilon I\) strictly increases the reward. The
smoothed occupation and covariance measures converge narrowly to
\((dt\,\mu_t,dt\,Q)\); the added covariance mass is
\(d\varepsilon\). Upper semicontinuity gives the reverse limiting
inequality. This proves \eqref{gen-eq:analytic-action-limit} and its
strict finite-\(\varepsilon\) comparison.
\end{proof}

\begin{theorem}[Analytic marginal curves can force loss of continuous-path compactness]
\label{gen-thm:analytic-instability}
For every \(d\ge2\), there are everywhere positive, real analytic
full marginal curves \(\mu^\varepsilon\) with the following properties.
Each curve admits a unique strong Markov realization for an explicitly
specified smooth globally bounded uniformly elliptic covariance field
\(a^\varepsilon\), whose spatial derivatives of every order are bounded.
The curves converge uniformly in \(W_2\) to an It\^o-feasible compact
affine curve \(\mu\), and
\begin{equation}\label{gen-eq:analytic-values}
 \cJ(a^\varepsilon)\longrightarrow \Vfull(\mu),\qquad
 \Vfull(\mu^\varepsilon)\longrightarrow \Vfull(\mu),\qquad
 \Vfull(\mu^\varepsilon)-\cJ(a^\varepsilon)\longrightarrow0.
\end{equation}
For every \(\varepsilon_n\downarrow0\), every sequence of continuous
martingales \(M^n\) with marginals \(\mu^{\varepsilon_n}\) and
\[
 \Vfull(\mu^{\varepsilon_n})-\cJ(M^n)\longrightarrow0
\]
has no weakly convergent subsequence on \(C([0,1];\R^d)\) with its
uniform topology. Singular continuous bracket clocks are permitted
in these competitors.
\end{theorem}

\begin{proof}
Use the necessary-jump curve of~Sections~\ref{sec:potential}--\ref{sec:relaxation} and Theorem~\ref{thm:jump}. In its notation,
\[
 \mu_t=Z^{-1}\{\rho(x)dx+(1-t)(\delta_z+\delta_0)
                         +t(\nu_0+\nu_S)\},
 \qquad Q=Z^{-1}(Q_0+S).
\]
The support lies in the ball of radius two. The fixed density
\(\rho/Z\) is positive almost everywhere in that ball. The singular
segment and the fixed source point lie in its unit ball. On any annulus
outside radius \(r_0\in(1,2)\), the Hessian in that construction has a
positive lower bound, and
\(Q_0=\rho H^{-2}dx\). Hence
\eqref{gen-eq:outer-domination} holds with
\(\zeta=\rho dx/Z\). Lemma~\ref{gen-lem:analytic-regularization}
therefore applies, with
\(\mu_t^\varepsilon=\mu_t*\gamma_{\varepsilon(1+t)}\).
Its action converges to
\(\mathcal F(m,dtQ)=\Vfull(\mu)\). The explicit Gaussian coupling gives
\(\sup_tW_2^2(\mu_t^\varepsilon,\mu_t)\le2d\varepsilon\).
Proposition~\ref{gen-prop:usc}, together with the feasible fields
\(a^\varepsilon\), proves all of \eqref{gen-eq:analytic-values}.

Suppose a continuous near-optimal sequence had a weakly convergent
subsequence on continuous path space. Couple each \(M^n\) to a Brownian
motion \(W^n\) which realizes its absolutely continuous continuous-bracket
reward, as in the proof of Theorem~\ref{gen-thm:attainment}. Brownian
laws are tight, so the joint laws have a further continuous-path
limit \((M,W)\). Their terminal second moments are uniformly
integrable: all terminal marginals are the convolution of a fixed
compactly supported law with Gaussians of variances tending to zero.
The same closure of martingale and Brownian-compatibility identities
used in Proposition~\ref{gen-prop:usc} makes \(M\) a continuous
martingale with the exact limiting marginals, and \(W\) Brownian in
their joint filtration. Terminal product expectations converge, so
\[
 \E[M_1\cdot W_1]
    =\lim_n\cJ(M^n)=\Vfull(\mu).
\]
The Brownian coupling bound yields
\(\cJ(M)\ge \Vfull(\mu)\); feasibility gives equality. This is a continuous
optimizer for the necessary-jump curve, contradicting
Theorem~\ref{thm:jump}, which excludes continuous attainment even
with singular continuous brackets. The contradiction proves the
asserted failure of compactness.
\end{proof}

The ellipticity and derivative constants in this theorem depend on
\(\varepsilon\). The result establishes instability under analytic,
everywhere-positive marginal regularization. It does not assert
nonattainment for any fixed \(\varepsilon>0\); that question requires
additional information about the optimizer of the regularized curve.

\section{Scope of the obstruction}\label{sec:scope}

The example has genuine It\^o realizations throughout the full time interval. The failure of attainment is therefore an optimization obstruction within an already feasible class. Its mechanism is spatial concentration of covariance into a segment flux singular to the occupation measure. There is no escape to infinity, and \eqref{eq:time-trace} excludes concentration in physical time at the level of the expected covariance measure.

The relaxed optimizer is unique as a matrix measure. Theorem~\ref{thm:jump} realizes it by a c\`adl\`ag martingale with at most one jump, through the sum of continuous covariance and jump-chord flux. This statement concerns the combined flux; it does not assert uniqueness of the stochastic process. No continuous martingale can attain the same action, even with a singular continuous bracket. Corollary~\ref{cor:singular-path} shows that optimizing sequences in this entire continuous class have no subsequence converging in the continuous-path topology. No assertion about a particular Skorokhod-topology limit is needed.

The common covariance budget in the full-marginal selection theorem of~\cite{FMC} prevents exactly this concentration. Here every fixed nonempty budget class has an attained optimum, separated from \(V\) by \eqref{eq:budget-gap}. The unrestricted value is recovered only through a sequence that leaves every such fixed budget.

The interior density is positive almost everywhere and constant in time, while the atoms and the outer-sphere measure carry the marginal evolution. The construction does not assert nonattainment for curves having only smooth strictly positive densities. Section~\ref{gen-sec:analytic} supplies the regularization analysis: analytic positive marginal curves recover the optimal value as the regularization vanishes, while continuous near-optimal path laws fail to be compact. This limiting statement does not decide continuous attainment for one fixed regularized curve.

For calibration, the grid result states that action values and every one-time law can converge while the continuous path models have no convergent subsequence. The missing information is the concentrated covariance increment. Its amount and direction are both fixed by \eqref{eq:sequence-loss}, and the relaxed full-marginal equation retains it through the uniquely determined segment flux.

\end{document}